\documentclass[11pt,a4paper]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,microtype,mathrsfs}
\usepackage[hidelinks,unicode,
  pdftitle={An explicit conditional bound for the Frey--Mazur conjecture over Q},
  pdfauthor={Yutong Zhang and Yaoran Yang}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\rad}{rad}
\newcommand{\src}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[An explicit conditional Frey--Mazur bound]
  {An explicit conditional bound\\ for the Frey--Mazur conjecture over $\Q$}
\author[Y. Zhang]{Yutong Zhang}
\author[Y. Yang]{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{14 December 2026}
\begin{document}
\begin{abstract}
Assuming an integer Jacobian inequality, we give an explicit
constant $C_*$ such that, for any prime $p>C_*$, elliptic curves
over $\Q$ with isomorphic $p$-torsion Galois modules are
$\Q$-isogenous. The definition of $C_*$ involves only
integer exponentiation and finite iteration. The argument
dispenses with bounds for the number of rational points and with
the determination of a Bombieri--Lang exceptional set.
The theta nulls of a family of principally polarized quotients
give independent tangent vectors. Their exterior product yields
a lower bound for a sum of local logarithmic Jacobians, whereas
the upper bound counts each prime of bad reduction only once.
\end{abstract}
\maketitle

\section{Introduction}

The Frey--Mazur conjecture asks for a constant, independent of
the elliptic curves $E,F$ over $\Q$, beyond which an isomorphism
$E[p]\simeq F[p]$ of $\operatorname{Gal}(\overline\Q/\Q)$-modules
forces a $\Q$-isogeny between $E$ and $F$. The conjectural
cutoff $17$ remains open.

Turca\c{s}~\cite{T} uses principally polarized quotients to
study Serre's uniformity question. The manuscript
\emph{Uniform Frey--Mazur bounds and the growth of adelic images}
combines this construction with uniform bounds for rational
points. Here the quotients provide independent differentials.
The arithmetic hypothesis is the integer Jacobian estimate
of~\cite{IJ}, used in the proof of Vojta's conjecture in~\cite{V}.

\begin{thm}\label{th:main}
Assume Hypothesis~\ref{in:arith} and define $F_j$ by
\eqref{eq:hierarchy}. Let $E,F$ be elliptic curves over $\Q$
and let $p$ be a prime satisfying
\[
 p>C_*=2^{2^{J}},\qquad J=F_{132}(10^{100000}).
\]
If $E[p]\simeq F[p]$ as Galois modules, then $E$ and $F$ are
$\Q$-isogenous.
\end{thm}

Theorem~\ref{th:jac} gives a quantitative form of the logarithmic
Jacobian estimate of~\cite[\S8]{V}. Proposition~\ref{prop:gen}
applied to $X$ and $X-1$ first gives the height comparison
in Lemma~\ref{lem:ell}.
The construction in Section~\ref{sec:ell} produces marked
abelian fourfolds with good reduction outside a common finite
set of primes. Sections~\ref{sec:theta}
and~\ref{sec:local} identify the tangent directions at their
theta nulls and compare logarithmic differentials with the
N\'eron lattices. In Section~\ref{sec:finish},
Lemma~\ref{lem:budget} controls the algebraic relations used both
to lift the theta nulls and to account for primes introduced
by the choice of coordinates. The lower bound for the exterior
product grows with the number of independent directions, while
the contribution of the common set of primes is independent of
that number.

\section{Arithmetic input and finite parameters}\label{sec:joint}

All logarithms are natural and $\log^+ t=\log\max(1,t)$ for
$t\ge0$. For $a/b\in\Q$ in lowest terms,
$h(a/b)=\log\max(|a|,|b|)$. For a nonzero integral polynomial
$h_{\rm c}$ denotes the log of the largest absolute coefficient.
For a polynomial over $\Q$ taken up to scaling use the primitive
integral representative. Take $h_{\rm c}(0)=-\infty$ for coefficient
bounds. At a place $v$ of a number field $K$ above $\nu$ of $\Q$,
the absolute value extends the usual one, with $|q|_q=q^{-1}$.
The weight in the absolute logarithmic height is
$\mu_v=[K_v:\Q_\nu]/[K:\Q]$.

Write $f^{[r]}$ for $r$-fold iteration. For integers $u\ge10^6$ put
\begin{equation}\label{eq:hierarchy}
 F_0(u)=2^{u^{100}},\qquad
 F_{j+1}(u)=F_j^{[F_j(u)]}(u)\quad (j\ge0).
\end{equation}
For fixed $j$, primitive recursion on $r$ gives $F_j^{[r]}(u)$
from $F_j$. Induction on $j$ therefore gives a primitive recursive
function at each fixed level, in particular at level $132$.
All arguments of the $F_j$ are integers. For $d\ge1$, $b\ge0$ and
a tuple $x$, write $\mathcal I(x;d,b)$ for the condition
\[
 P(x)\ne0\quad\text{for all }0\ne P\in\Z[X_1,\ldots,X_{\#x}]
 \text{ with }\deg P\le d,\quad h_{\rm c}(P)\le b .
\]
The empty tuple passes the test. Write $\mathcal I(x;d)$ for
$\mathcal I(x;d,d)$. Put $\mathcal E(t)=\exp^{[100]}(t)$.

\begin{hyp}\label{in:arith}
Let $b,c,H_0$ be real with $b\ge10$, $c\ge1$ and
$H_0\ge\mathcal E(b+c)$.
Suppose $z\in\Z^r$, $1\le r\le b$. Take a nonempty list of
at most $b$ rational maps $Y_a=N_a/Z$ of $r$ variables into $r$
variables with one common denominator. The polynomials $Z,N_{ai}$
are integral of degree at most $b$ and log coefficient size at
most $H_0/\mathcal E(b+c)$. Assume the following.
\begin{itemize}
\item $Z(z)\ne0$, all $Y_{ai}(z)$ are nonzero integers and the
ordinary Jacobian determinants $D_a(z)$ are nonzero.
\item The absolute values of the input and output coordinates are
at most $e^{H_0}$, and $\mathcal I(z;\mathcal E(b),H_0/c)$ holds.
\end{itemize}
For an arbitrary index $a(\nu)$ at every place of $\Q$ one has
\begin{equation}\label{eq:IJ}
 \sum_{\nu}\log |D_{a(\nu)}(z)|_\nu
        -\sum_{i=1}^r\log |Y_{a(\infty)i}(z)|\le H_0/b .
\end{equation}
\end{hyp}

In the namespace \texttt{OAI.NumberTheory.EffectiveVojta.Jacobian}
of~\cite{IJ}, \texttt{integer\_jacobian\_bound} has type
\texttt{IntegerJacobianBound}, defined there as
\texttt{IntegerJacobianEstimate 100}. The coordinate and chart
index sets have cardinalities $r$ and $\#\{a\}$.
The definition of \texttt{clearedJacobian}
uses $\det(Z\partial_j N_{ai}-N_{ai}\partial_j Z)$.
This differs from the ordinary determinant by $Z(z)^{2r}$,
independent of $a$, whose log sum is zero. The gauge mean over
$\Q$ is the sum over the ordinary places, with the last term in
\eqref{eq:IJ} used only at infinity. The sum is finite since the list
is finite and all determinants are nonzero. Increasing $c$
raises the threshold for $H_0$ but leaves the degree
$\mathcal E(b)$ in the avoidance condition unchanged.

Sutherland~\cite{S} records a successful kernel replay of this
module. The comparator discrepancy in the three Vojta challenges
concerns auxiliary proof terms. The deduction here takes
\eqref{eq:IJ} as its arithmetic hypothesis.

\section{Bounds for algebraic operations}\label{sec:budget}

The elimination estimates will be uniform in the height parameter
$L$. For an integer $b\ge10^6$ and $L\ge1$, a list of size
$(b,L)$ has at most $b$ scalar entries and involves at most $b$
independent variables. All total degrees are at most $b$ and all
logarithmic coefficient bounds are at most $bL$. These bounds
apply to the whole list, including any auxiliary coefficients
in a proposed operation. A polynomial counts as one entry.
A rational function is represented by an integral numerator
and denominator. An algebraic function of $X$ is specified by a
primitive irreducible polynomial in $\Z[X,Z]$ of positive $Z$-degree
and a root in a common algebraic closure of $\Q(X)$.
In one layer there are at most $b$ instructions, with all
expressions, matrix entries and indices specified within the
current bounds. Factoring returns the nonconstant primitive
factors, up to sign, with multiplicities. A bound on the number of
coefficients of any one of them is $(b+1)^{b+1}$. A size bound for a
finite set of primes means a bound for the sum of $\log q$, counting
each prime once.

\begin{lem}\label{lem:budget}
Let the input list have size $(b,L)$.
\begin{enumerate}
\item One layer of polynomial substitution, differentiation,
determinants or resultants of order $\le b$, or factorization
of nonzero polynomials gives a list of size $(F_0(b),L)$.
At algebraic arguments of heights $\le bL$, the resulting
polynomials and rational functions, wherever defined, have
absolute height $\le F_0(b)L$. This bound uses the local weights
$\mu_v$, including the number of summands in the archimedean estimate.
\item One layer adjoining roots of nonzero univariate polynomials
over the field of the entries, taking first derivatives of individual
algebraic functions, or forming rational expressions in the
entries gives size $(F_1(b),L)$. Each expression, including each coefficient of an equation
for a new root, is given by a quotient of integral polynomials
of degree at most $b$ in the independent variables and previous
entries, with the same coefficient bound $bL$. Denominators must be nonzero on the chosen component.
A nonzero resulting function cannot vanish at a regular
evaluation satisfying $\mathcal I(X;F_1(b),F_1(b)L)$, where the test
is on the values of the independent variables. At such a point
the roots of the separate equations, after removing repeated
factors, lift to analytic germs. For a prescribed joint component
the specialized roots must be taken on that component.
For up to $b$ such layers with successively updated bounds one
may replace $F_1$ by $F_2$.
\item Let $Y$ be a subtuple of the list of algebraic functions
obtained in part~\textup{(2)}. If its generic differential rank over
$\Q$ is less than its length, there is a nonzero integral relation
of degree at most $F_3(b)$ and logarithmic coefficient bound
at most $F_3(b)L$.
\end{enumerate}
\end{lem}
\begin{proof}
Write $\|P\|_1$ for the sum of the absolute values of the
coefficients. It is submultiplicative, and
$\log\max(1,\|P\|_1)\le W=bL+(b+1)\log(b+1)$ at the input.
In $P(P_1/Q_1,\ldots,P_s/Q_s)$ take the common denominator
$\prod_i Q_i^{\deg P}$, with $Q_i=1$ allowed. Each monomial
then involves at most $s\deg P$ factors. The logarithms of the
two sum norms are bounded above by $(1+b^2)W$ for nonzero
outputs. A determinant of order $b$ uses at most $b!$ products
of $b$ entries. To bound factors substitute powers of a
single variable with exponents $(b+1)^j$ for the variables, starting
at $j=0$. This preserves all coefficients in the input and its
factors. A univariate integral factor has log coefficient size at most
the log sum norm of the product plus the degree of the product
times $\log 2$, by multiplicativity of Mahler measure. These estimates
even with a Sylvester matrix of size $2b$ fit within $F_0(b)$.
For algebraic number evaluation use the triangle inequality at infinity,
the maximum at finite places, and the sum of the input heights.
For a root $\alpha$ of $\sum_{i=0}^d a_i Z^i$ with $a_d\ne0$,
\[
 \max(1,|\alpha|_v)\le
 c_v\,\frac{\max_i|a_i|_v}{|a_d|_v},\qquad
 c_v=2\ \text{at infinity},\quad c_v=1\ \text{otherwise}.
\]
Thus $h(\alpha)\le h([a_0:\cdots:a_d])+\log 2$ by the
product formula. These estimates, also for the cleared
numerators and denominators of a rational expression, are
bounded by $F_0(b)L$.

For the second assertion take the tensor product over $\Q(X)$ of the
algebras for the separate defining polynomials of the entries made
monic. Its dimension is at most $b^b$. It splits over the algebraic
closure as a product indexed by choices of roots, even if the
entries in the intended tuple are dependent. Clear denominators
in the equation for a new root, obtaining $P(Z)$ in this tensor
algebra, nonzero on the chosen component. Form the determinant
of multiplication by $T+P(Z)$ and take its
lowest nonzero coefficient in $T$. This is the product of the
nonzero specialized polynomials over all choices of roots. It works
also for a quotient by taking $P(Z)=D Z-N$ with $D\ne0$ on
that component. Clear the remaining denominators and factor
over $\Q$. The new root satisfies one of the resulting
irreducible equations. For an existing root $\alpha$ of its
irreducible equation $R(X,Z)$, use
$\partial_i\alpha=-R_{X_i}(X,\alpha)/R_Z(X,\alpha)$.
For the count, the matrices for the old entries in the tensor
power basis have order at most $b^b$. Use companion matrices
on the corresponding factors, and scalar matrices for rational
entries. Compute the numerator and denominator of each
coefficient separately. Each has at most $(b+1)^{2b+1}$
monomials, with at most $b$ factors per monomial. For an
equation of degree at most $b$, multiply the matrix for each
numerator by the matrices for the other denominators, at
most $b$ more multiplications. No division in the tensor
algebra is needed. Clear scalar denominators in the matrix
before taking its determinant. These operations on matrices
over $\Q(X)$ reduce to polynomial operations on pairs of
numerators and denominators. There are fewer than
$(2b+2)^{20b+20}$ scalar operations before the determinant,
even with ordinary matrix multiplication and a separate copy
for every instruction. The determinant, coefficient extraction
and factorization then use part~\textup{(1)}.
Include the leading coefficients, discriminants and nonzero
constant terms of the resulting
irreducible equations among the tests. Off the leading
coefficients and discriminants the separate equations define a
finite \'etale cover. A geometric point of a fibre gives a unique
local branch through that point, by the implicit function theorem.
Distinct roots of one irreducible factor stay distinct by its
discriminant, and roots of distinct factors by their resultants.
If a function is nonzero on a component, its primitive minimal
equation has a nonzero constant term, so the corresponding test
excludes a zero value. In a tower, impose this test also on
denominators and on the value of each defining equation after
substitution of the candidate germs. An equality at the point
then holds on the chosen branch whenever the difference is
among the expressions covered by the bounds.

Testing the substituted equation requires one more elimination.
Adjoin a candidate root by its irreducible equation to the
original tensor algebra. For the difference $G$ being tested,
clear denominators and take the lowest nonzero coefficient of
$\det(TI+M_G)$, where $M_G$ is multiplication by the cleared
difference. This coefficient is the product of its nonzero
conjugate values. Away from the scalar denominators, its
nonvanishing excludes specialization to zero of any of these
values. The new matrix order is at most $b^b$ times the degree
of the candidate equation. For each candidate factor this construction uses the
original expressions in the old entries and one new root.
It can be carried out simultaneously for all factors by
increasing the current bound $t$ to $F_0(t)$ to hold the
copies, the matrices and their pairwise resultants. In particular,
the number of successive operations does not depend on the
number of factors. The two eliminations and their nonvanishing
tests take fewer than $F_0(b)$ layers of part~\textup{(1)} in
total, giving the bound $F_1(b)$. Iterating at most $b$ times
gives $F_2(b)$.

For part~\textup{(3)} let $r$ be the generic differential
rank. In characteristic zero $r=\operatorname{trdeg}_\Q
\Q(Y)$. Keep the $r$ input variables of a nonzero $r$-minor and specialize
the others to small nonnegative integers. To do this preserve a
nonzero coefficient in the kept variables of the product of
the leading coefficients, discriminants, denominators and the
nonzero constant term of a minimal equation for the minor.
For rank zero omit the minor. In the variables to be specialized
the grid from zero through the degree of the product suffices.
The restriction can be made on the irreducible component of
the joint equations corresponding to the chosen tuple.
Indeed, over the localized polynomial ring the cover is finite
\'etale and the base is normal and connected. Each irreducible
component is open and closed, with nonempty open and closed
image, hence maps onto the base. Over the generic point of the
chosen $r$-plane the minor remains nonzero on this component.
Differentiation in the kept variables commutes with the restriction
by the implicit derivative formula. The restricted branch has
image closure over $\Q$ contained in the original irreducible
closure and of the same dimension $r$. The two closures agree.
Thus an equation valid on all restricted branches suffices.

Put $b'=F_2(b)$. This bounds the equations on the plane,
with logarithmic coefficient bound $b'L$. Indeed the initial
$b$ layers followed by differentiation, a determinant, its
equation, the product above and grid specialization take at most
$2b+20<F_1(b)$ applications of $F_1$ with updated argument.
The grid coordinates have height at most the logarithm of the
current degree bound. In the tensor algebra of dimension at most
$R=(b')^{b'}$ on the plane, express all monomials in $Y$ of total
degree $\le N$ in the power basis. A common denominator is the
$N$th power of the product of the leading coefficients. The numerators
have degree $\le 2(b')^2N$ in the kept variables, by multiplying
companion matrices with this common one-step denominator. Their log
sizes are at most $N F_0(b')L$ by the same multiplication.
For $N=F_0(b')$ the column and row counts satisfy
\[
 \binom{N+\#Y}{\#Y}\ge \frac{N^{r+1}}{(r+1)!}
 >R(3(b')^2N)^r\ge R\binom{2(b')^2N+r}{r}.
\]
Indeed $(r+1)!\,R(3(b')^2)^r<N$ for $r\le b'$.
Choose a maximal nonsingular minor of order $t$ and one
additional column. Cramer's rule gives a nonzero integral
kernel vector of log size at most
$\log(t!)+tNF_0(b')L$, with the zero-rank case given by
a coordinate vector. Since $t\le R(3(b')^2N)^r<F_0(N)$,
both the degree and the logarithmic coefficient bound are
at most $F_3(b)$ and $F_3(b)L$, respectively.
\end{proof}

\begin{rem}\label{rm:resources}
For fixed $L$ all logarithmic coefficient bounds are linear
in $L$. The primes at which some nonzero rational constant
fails to be a unit have total weight at most twice the sum
of the heights. For an algebraic number $\alpha$ of degree $d$,
\[
 \sum_\nu\max_{\iota:\Q(\alpha)\hookrightarrow\overline{\Q}_\nu}
       \log^+|\iota\alpha|_\nu\le d\,h(\alpha).
\]
Indeed the sum over all embeddings at $\nu$ dominates the maximum.
For reciprocal bounds apply this also to $\alpha^{-1}$.
For a finite list sum these estimates over the entries. In every
application of this maximum the arguments of the defining
equations are rational and the specialized equations are nonzero.
The degrees of the values are then bounded by the degrees of
those equations, so one further application of $F_1$ suffices.

For integral $t\ge10^6$ all $F_j$ are strictly increasing and
$F_j(t)\ge F_0(t)>t$. If $i_1,\ldots,i_s\le j$ and $s<F_j(t)$,
then
\[
 F_{i_s}\circ\cdots\circ F_{i_1}(t)
 \le F_j^{[s]}(t)<F_{j+1}(t).
\]
At a stage of size $t$, a choice of at most $(2t+2)^{4t+4}$
outputs, each with at most that many entries of the current
size, can first be included by replacing $t$ with $F_0(t)$.
These conventions apply also to the number of variables and
to the auxiliary expressions used for nonvanishing tests.
\end{rem}

\section{From integral to logarithmic Jacobians}\label{sec:jac}

Throughout this section assume Hypothesis~\ref{in:arith}.
For a finite set $S$ of places of $\Q$ put
$s(S)=\sum_{q\in S,\ q<\infty}\log q$. An algebraic chart
$f$ in $n$ variables is an $n$-tuple of nonzero algebraic
functions in a common finite extension of $\Q(X_1,\ldots,X_n)$ with
\[
 J_f=\det\left(\frac{\partial_j f_i}{f_i}\right)\ne0 .
\]
A chart with rational entries is called rational. A list of charts
is nonempty, and its size is measured on the concatenated list
of scalar entries, including the defining equations. A branch
of a chart is a simultaneous specialization of its entries on
the chosen component. Characteristic zero gives a unique extension
of the derivations $\partial_j$ to the function field of that
component.

\begin{prop}\label{prop:gen}
Let $u\ge10^6$ and $w\ge F_{102}(u)$ be integers. Suppose
$H\ge F_{102}(w)$ and put $L=H/F_{102}(w)$. Let $x\in\Q^n$
satisfy $1\le n\le u$, $h(x_i)\le uH$ and
$\mathcal I(x;F_{102}(u),H/w)$. Let the list of rational charts
have size $(u,L)$, and let $S$ contain infinity and the denominator
primes of all $x_i$. Then
\begin{equation}\label{eq:rat}
             \sum_{\nu\in S}\log\max_f |J_f(x)|_\nu\le s(S)+H/u .
\end{equation}
\end{prop}
\begin{proof}
To apply \eqref{eq:IJ}, the numerator and denominator of each
$x_i$ are treated as independent variables. Two further variables
for each group of primes will allow division by common prime
powers while preserving integrality of the values.
Write $x_i=a_i/b_i$ in lowest terms, $b_i>0$, and $z_0=(a_i,b_i)_i$.
Use $d\log(P/Q)=d\log P-d\log Q$ on each entry of each chart.
Multilinearity gives at most $2^n$ terms. The triangle inequality
introduces this factor only at infinity.
Keep each resulting polynomial chart with nonzero determinant.
Homogenize its entries separately in each pair $(A_i,B_i)$ by
multiplying by powers of $B_i$. Adjoin the $n$ entries $B_i$.
Call the resulting list of $r=2n$ polynomials $P=(P_j)_{j=1}^r$.
Let $D_P$ be its ordinary Jacobian determinant and put
$J_P=D_P/\prod_j P_j$. In exterior products the terms in
$d\log B_i$ from homogenization disappear. Since
$d(A_i/B_i)\wedge d\log B_i=dA_i\wedge dB_i/B_i^2$,
\begin{equation}\label{eq:hom}
        J_P((A_i,B_i)_i)=\pm J_{\rm old}((A_i/B_i)_i)\prod_i B_i^{-2},
\end{equation}
where $J_{\rm old}$ is the logarithmic determinant of the
corresponding polynomial chart before homogenization.
The nonzero factors and determinants before homogenization have
degree at most $F_1(u)$ and coefficient log size at most $F_1(u)L$
after clearing denominators by Lemma~\ref{lem:budget}.
Since $F_1(u)w<F_{102}(w)$, they are nonzero at $x$.
Consequently all entries and determinants in \eqref{eq:hom}
are nonzero at $z_0$.
At each $\nu\in S$ choose $P(\nu)$ maximizing $|J_P(z_0)|_\nu$.
As the $b_i$ are units outside $S$, the left side of \eqref{eq:rat}
is at most
\[
                n\log 2+\sum_{\nu\in S}\log|J_{P(\nu)}(z_0)|_\nu .
\]

For a finite $q\in S$ put $v_j(q)=v_q(P(q)_j(z_0))$,
$V(q)=\sum_j v_j(q)$. Put $B=F_0(u)$. The total of
$V(q)\log q$ is at most $BH$. Indeed there are $\le u2^u$
charts, each with at most $2u$ entries. For each entry the sum
of the multidegrees is at most $2u^2$. Its logarithmic absolute
value at $z_0$ is bounded by
$uL+(u+1)\log(u+1)+2u^3H\le 10u^4H$.
Put $E=B^2$ and for $V(q)>0$ take
\[
   m_q=\max(1,\lfloor\max_j v_j(q)/E\rfloor),\qquad
   e_j(q)=\lfloor v_j(q)/m_q\rfloor .
\]
Group these primes by the polynomial chart $P(q)$ and the vector
$e(q)$. Write $\gamma$ for a nonempty group,
$g_\gamma=\prod_{q\in\gamma} q^{m_q}$ and $d_\gamma=\sum_j e_j(\gamma)$.
Then $1\le d_\gamma\le 2rE$, $g_\gamma^{e_j(\gamma)}$ divides
$P(\gamma)_j(z_0)$, and
\begin{equation}\label{eq:round}
 \sum_{q\in S,\ q<\infty}V(q)\log q
  \le s(S)+\sum_\gamma(d_\gamma-1)\log g_\gamma
                   +(r+1)BH/E .
\end{equation}
For $V(q)>0$ write $v_j(q)=m_q e_j(q)+r_j$, $0\le r_j<m_q$.
Then $V(q)-1-m_q(d_\gamma-1)=m_q-1+\sum_j r_j$.
This is zero for $m_q=1$ and otherwise at most
$(r+1)\max_jv_j(q)/E$. A prime with $V(q)=0$ contributes
only on the right of \eqref{eq:round}.
There are at most $u2^u(2E+1)^r$ groups and
$\sum_\gamma\log g_\gamma\le BH$.

\smallskip\noindent\emph{Integral values on each group.}
Let $A=F_1(u)$ and $\eta=A^{-2}$. Choose positive integers
$\mu_i,\sigma_\gamma,\lambda_\gamma\le e^{\eta H}$, to be
specified below. Use as the integral input to \eqref{eq:IJ}
\[
    z=(z',T,U),\qquad z'=(\mu_i a_i,\mu_i b_i)_i,\qquad
 T_\gamma=g_\gamma\sigma_\gamma,\quad
 U_\gamma=\sigma_\gamma\lambda_\gamma .
\]
Each map fixes the coordinates $T,U$. For its first $r$ entries
take the following list of maps.
\begin{itemize}
\item the identity and all the polynomial charts $P$,
\item for each group $\gamma$, the entries
\[
             P(\gamma)_j\, (U_\gamma/T_\gamma)^{e_j(\gamma)}
                                      \quad(1\le j\le r).
\]
\end{itemize}
On evaluation, $U_\gamma/T_\gamma=\lambda_\gamma/g_\gamma$,
so these extra maps have nonzero integral values by the divisibilities
and multihomogeneity. A common denominator is
$Z=\prod_\gamma T_\gamma^{2E}$. All ordinary Jacobian determinants
are nonzero by block triangularity and \eqref{eq:hom}.
The data with $T,U$ treated as entries of the input are polynomials
of degree $\le A$ after clearing this denominator, with log coefficient
sizes $\le A L$. In fact the number of groups times $10rE$,
the number of variables and maps, and all original polynomial
degrees together are $\le A$. The constants $g_\gamma$ occur only
in the input values. The avoidance condition applied to $X_i$
gives $a_i\ne0$, so the identity map also has nonzero coordinates.
All $T_\gamma$ are positive. The logarithms of the absolute
values of the inputs and outputs are at most $A^2H$ by the bound
on the polynomial values, $\sum_\gamma\log g_\gamma\le BH$ and
the bounds on $\mu_i$ and $\lambda_\gamma^{e_j(\gamma)}$.

\smallskip\noindent\emph{Avoidance of low-height relations.}
In \eqref{eq:IJ} take
\[
       H_0=F_3(u)H,\qquad b=F_4(u),\qquad c=F_5(w).
\]
For integers $t\ge10^6$, iteration of $e^t<F_0(t)$ gives
$\mathcal E(t)\le F_0^{[100]}(t)<F_1(t)$. Also $b+c\le2F_5(w)<F_5^{[2]}(w)$,
so $\mathcal E(b+c)<F_6(w)$. Thus $H_0\ge\mathcal E(b+c)$ and
$AL\le H_0/\mathcal E(b+c)$.
Set $d=\lfloor\mathcal E(b)\rfloor$, $h_0=H_0/c$.
Every nonzero test polynomial of degree at most $d$ and log size
at most $h_0$ stays nonzero as a polynomial in
$(\mu,\sigma,\lambda)$. First, separate the powers of $T,U$.
For a nonzero coefficient take a nonzero multihomogeneous part
in the original pairs. It stays nonzero on $z_0$, since
dehomogenization is injective in fixed multidegree, $d<F_{102}(u)$
and $h_0\le H/w$. Distinct multidegrees give distinct monomials
in $\mu$. Second, different powers $T^\alpha U^\beta$ give
different powers $\sigma^{\alpha+\beta}\lambda^\beta$ with nonzero
scalar $g^\alpha$.

The number of tests is at most $(3e^{h_0})^{(d+1)^A}$.
Each transformed test has degree at most $2d$ and therefore excludes
at most a fraction $2d/\lfloor e^{\eta H}\rfloor$ of the integer
box, by induction on the number of variables. The logarithm of
the resulting union bound is at most
\[
 (d+1)^A(\log 3+H_0/c)+\log(4d)-\eta H .
\]
Here $d<F_5(u)$ and $(d+1)^A<F_7(u)$.
Since $w\ge F_{102}(u)$, both $c$ and $H$ exceed
$16A^2F_7(u)F_3(u)$. The first two terms together are
less than $\eta H/2$. A single choice of all the parameters
therefore works for the groups already determined by $z_0$.

\smallskip\noindent\emph{Sum of the local contributions.}
Use the identity outside $S$, the chosen polynomial map at infinity,
and at finite $q\in S$ its group map if $V(q)>0$, the ordinary
chosen polynomial map otherwise. The archimedean contribution to
\eqref{eq:IJ} is precisely
\[
 \log|J_{P(\infty)}(z_0)|-2\sum_i\log\mu_i
             -\sum_\gamma\log(g_\gamma\sigma_\gamma^2\lambda_\gamma).
\]
At finite $q\in S$ the ordinary determinant $D_{P(q)}(z')$
equals $D_{P(q)}(z_0)$ times $\prod_i\mu_i^{k_i(P(q))}$, with
$k_i(P)=\sum_j\deg_i P_j-2$ by \eqref{eq:hom}. Here $\deg_i$
counts total degree in pair $i$. The exponents are nonnegative
for nonzero determinants and at most $4u^3$. Thus the total log
loss here is at most $4u^3\sum_i\log\mu_i$. In group $\gamma$
the modification adds, in sum over its primes, at least
$d_\gamma(\log g_\gamma-\log\lambda_\gamma)$ by the block
determinant. Finally
\[
  \log|D_{P(q)}(z_0)|_q=
        \log|J_{P(q)}(z_0)|_q-V(q)\log q .
\]
By \eqref{eq:round} the left side of \eqref{eq:IJ} is at least
\[
 \sum_{\nu\in S}\log |J_{P(\nu)}(z_0)|_\nu-s(S)-\mathscr E,
\]
where the error $\mathscr E$ is bounded by
\[
 (r+1)BH/E+(4u^3+2)\sum_i\log\mu_i
 +\sum_\gamma\big(2\log\sigma_\gamma+(d_\gamma+1)\log\lambda_\gamma\big).
\]
The last two sums are together at most $A\eta H$ since
$(4u^3+2)n+\sum_\gamma(d_\gamma+3)\le A$. Dividing the total
error by $H$ gives
\[
 \frac{n\log 2}{H}+\frac{F_3(u)}{F_4(u)}
       +\frac{2n+1}{F_0(u)}+\frac1{F_1(u)}<\frac1u .
\]
This proves \eqref{eq:rat}.
\end{proof}

\subsection{Relative logarithmic differentials}

\begin{lem}\label{lem:dom}
Let $U,V,W$ be disjoint lists of independent variables and take a
list of algebraic charts of size $(b,1)$ for the variables $(U,V)$
over $\Q(W)$. The size refers to equations over $\Z[U,V,W]$.
The determinant on the left below is taken with respect to
$(U,V)$, with $dW=0$.
At rational evaluations $(u',v,w')$ satisfying
$\mathcal I((u',v,w');F_{20}(b))$, write
\[
 L'=1+\max\bigl(\{0\}\cup\{h(z):z\text{ is an entry of }(v,w')\}\bigr).
\]
There exist a list of rational charts $g$ over $\Q$ in $U$
alone of size $(F_{20}(b),L')$ and constants $c_\nu\ge1$ with
$\sum_\nu\log c_\nu\le F_{20}(b)L'$ satisfying the following
bound at every place $\nu$. Choose a branch independently for
each chart, with all entries in that chart on the same component.
Then
\[
       \max_f |J_f(u',v,w')|_\nu\le
                 c_\nu\max_g|J_g(u')|_\nu .
\]
An empty block of variables has determinant one.
\end{lem}
\begin{proof}
Work over $\Q(W)$ and use the reduction of
\cite[Lemma 8.6]{V}. A rational entry requires no reduction.
For an entry $f$ of degree $d>1$ let $P$ be its minimal polynomial
over $\Q(U,V,W)$. At the chosen place and branch take $\alpha$
nearest to $f$ among $0$ and the roots of $P'$.
Writing $P(\alpha+T)=\sum_i c_iT^i$ and differentiating at
$T=f-\alpha$ gives
\[
 d\log f=\frac{\alpha}{f}d\log\alpha-
       \sum_i\frac{c_i(f-\alpha)^i}{P'(f)f}d\log c_i .
\]
Omit terms with zero logarithmic argument. Put
$R=|f-\alpha|_\nu$. Separability and the choice of $\alpha$
give $0<R\le |f|_\nu$ and $R\le |f-\beta|_\nu$ for every root
$\beta$ of $P'$. With multiplicities,
\[
 P'(f+T)=P'(f)\prod_\beta \bigl(1+T/(f-\beta)\bigr).
\]
Integrate from zero using $P(f)=0$, then translate
$T$ by $\alpha-f$. In the coefficient sum norm weighted by
$R^i$ at infinity these operations introduce factors at most
$R$ and $2^d$, and the product has norm at most $2^{d-1}$.
At a finite place use the weighted maximum norm. Integration
then introduces at most $R\max_{1\le j\le d}|1/j|_\nu$ and
translation does not increase the norm. It follows that the
coefficients in the expression for $d\log f$ are bounded by
$2^{2d+1}$ at infinity and $\max_{1\le j\le d}|1/j|_\nu$
elsewhere. The arguments $\alpha,c_i$ lie in the field generated
by $\alpha$, of degree at most $d-1$. Taking all
choices and expanding wedges thus reduces to rational functions,
up to these local bounds and numbers of summands at infinity.

If $U$ is nonempty, make an invertible rational linear change
among $U$ alone. Each numerator or denominator depending on $U$
can be made to have its full $U$-degree in the last variable $T$,
with leading coefficient in $\Q(V,W)$. Indeed the product of
their top $U$-homogeneous parts is nonzero. Choose the last
direction on the integer grid from zero through its degree,
away from its zero locus, and complete it to a basis with
coordinate vectors. If no polynomial depends on $U$, the top
wedge is zero. Retain the logarithmic differentials of the
leading coefficients and factor the monic parts over an
algebraic closure of the remaining function field. For two
factors $s=T-\alpha,t=T-\beta$ with different roots use
\[
    d\log s\wedge d\log t=(d\log s-d\log t)\wedge d\log(t-s).
\]
Equal factors give zero wedge. In each surviving top wedge there
remains precisely one such factor involving $T$. Its coefficient in
$dT$ is $1/(T-\alpha)$. For a monic polynomial $P$ having that
root, \cite[Lemma 8.4]{V} bounds its absolute value by the maximum
of $|P^{(j+1)}/P^{(j)}|_\nu$ for $0\le j<\deg_T P$, times $2$
at infinity or $\max_{1\le j\le\deg_T P}|1/j!|_\nu$ elsewhere.
All the derivatives in denominators are nonzero at the evaluation.
Indeed, if $M$ is the maximum of these successive
quotients, Taylor expansion of $P(\alpha)/P(T)=0$ bounds the
norm of its $j$th nonconstant term by
$(M|T-\alpha|_\nu)^j/|j!|_\nu$. At a finite place some term has
norm at least one. At infinity a product $M|T-\alpha|_\nu<1/2$
would give total norm at most $e^{1/2}-1<1$. This proves the bounds.
Repeat the reduction on the remaining variables until only
$V$ is left. The resulting $V$-determinants depend on $(V,W)$
alone. Bound the sum of their local positive logarithms, maximized
over the branches, by Remark~\ref{rm:resources}. This also
treats $U=\varnothing$ with the empty rational chart.

To reconstruct the rational charts, specialize $(V,W)=(v,w')$
and proceed in reverse order. The quotient
$P^{(j+1)}/P^{(j)}$ is the coefficient of $dT$ in
$d\log P^{(j)}$. Wedge this form with a top form in the remaining
$U$-variables. Its other components vanish in this wedge.
Pulling back by the linear change multiplies the determinants
on the two sides by the same factor. This gives rational charts
of $U$ after discarding the identically zero wedges. The
nonvanishing tests ensure that all denominators used in the
specialization are nonzero. At least one wedge survives since
the original chart is nondegenerate.

At current size $a$, one step in the degree reduction uses
derivatives, roots of derivatives, Taylor coefficients and their
equations. For each of at most $a$ factors there are at most
$(a+1)(a+2)$ choices of centre and logarithmic argument, including
zero as a possible centre. The total number of entries in the
expanded wedges is bounded by $(2a+2)^{4a+4}$. Include these
entries first as in Remark~\ref{rm:resources}. By
Lemma~\ref{lem:budget} the new size is at most $F_5(a)$.
Reducing all nonrational arguments in parallel decreases the
maximum of their degrees by at least one at each step. There are
at most $a$ steps, giving the bound $F_6(a)$.
In the rational elimination at size $a$ there
are at most $2a^2$ roots to consider per wedge. There are at most $a$
successive uses of the wedge identity per branch, with at most two
outputs each. Finding equations for root differences, taking
derivatives and applying the linear changes uses
at most $F_0(a)$ stages of cost $F_4$ on the current size. Thus
one entire variable, including the preceding degree reduction,
requires at most $F_9$ of the entering size. There are at most
$b$ variables. At a stage of degree $d$, the product of the
finite-place constants for a derivative or a Taylor estimate
is bounded by $d!$ by the product formula. The number of terms
in a sum enters only at infinity. The equations for the
$V$-determinants have bounded degree after the rational
specialization, and their heights are bounded by
Lemma~\ref{lem:budget} with scale $L'$. The $b$ eliminations,
these height and degree bounds, and the sum over the resulting
lists are bounded by $F_{20}(b)$ at scale $L'$, using
Remark~\ref{rm:resources}. All nonvanishing tests are made on
$(U,V,W)$ before specialization, at scale $1$.
\end{proof}

\begin{thm}\label{th:jac}
Let $u\ge10^6$ be an integer, $H\ge F_{130}(u)$ and
$1\le n\le u$. Suppose $x\in\Q^n$ satisfies
$h(x_j)\le uH$ and $\mathcal I(x;F_{130}(u))$.
Let the list of algebraic charts over $\Q$ have size $(u,1)$.
Let $S$ contain infinity and the denominator primes of $x$, with
$s(S)\le uH$. Then
\begin{equation}\label{eq:jac}
              \sum_{\nu\in S}\log\max_f |J_f(x)|_\nu
                        \le s(S)+H/u .
\end{equation}
At each place the maximum may range over all choices of roots
of the individual defining equations. A choice with identically
zero determinant contributes zero to the maximum.
\end{thm}

\begin{proof}
First take the union over the components of the separate
root equations for each chart. By Lemma~\ref{lem:budget} the
leading coefficients, discriminants and nonzero constant terms
remain nonzero at $x$. Every choice of roots above $x$ lies
on a component of this finite \'etale cover. Conversely, each
component maps onto the localized base, so at least one
nondegenerate branch occurs. Discard components on which the
determinant is identically zero. On every other component the
determinant stays nonzero by the same lemma. There are at most
$u^u$ choices per chart before this deletion. The maximum
is taken separately for each chart. No common embedding of
the fields of different charts is required. They are included
in the size estimates below, without changing $u$ in the hypothesis.

The passage from the height-dependent avoidance condition
of Proposition~\ref{prop:gen} to a fixed one uses two successive
choices of subtuples, following the differential argument
in~\cite[\S8.5]{V}. Put
\[
 \begin{aligned}
 d_0&=10u, & d_{i+1}&=F_{110}(d_i) &&(0\le i\le n+1),\\
 w_{n+1}&=d_{n+2}, & w_i&=F_{110}(w_{i+1}) &&(n\ge i\ge0).
 \end{aligned}
\]
The maximum length of a subtuple of $x$ satisfying
$\mathcal I(\cdot;d_i,H/w_i)$ is nonincreasing since both
thresholds increase with $i$. The $n+2$ lengths lie in
$\{0,\ldots,n\}$. Choose consecutive equal lengths at $i,i+1$
and a maximizing subtuple $u'$ for $i+1$. By maximality at
$i$, each omitted $x_j$ satisfies a
nonzero polynomial $P_j(u',x_j)=0$ of degree $\le d_i$ with integral
coefficients of log size at most $H/w_i$. At least one coefficient
of a positive power of the last variable stays nonzero, since
$u'$ passes the weaker test. Let $c$ list the integer coefficients
of all $P_j$, including zero coefficients if necessary. Its length
$m$ is at most $n(d_i+1)^{n+1}<F_0(d_i)$.

To keep track of their derivatives, set $a_0=F_1(d_i)$ and
$a_{j+1}=F_{104}(a_j)$ for $0\le j\le m$. Use the same consecutive
length argument on $c$ with the fixed tests $\mathcal I(\cdot;a_j)$.
Let $z$ be the chosen subtuple passing the stronger test $a_{j+1}$
and put $a=a_j$. Each omitted entry of $c$ satisfies a polynomial
over $z$ of degree and log size at most $a$, with at least one
nonzero coefficient of a positive power after specialization.
If $m=0$, take $j=0$ and $z$ empty. The bounds are
\[
 a_{m+1}\le F_{106}(d_i),\qquad
 \mathcal I((u',z);F_{103}(a)).
\]
For the first inequality, $m+1<F_{104}(a_0)$ and
$a_0<F_{104}(d_i)$. For the second, put $t=F_{103}(a)$.
A nonzero polynomial of degree and log size at most $t$ in
$(U,Z)$ stays nonzero as a polynomial in $U$ at $Z=z$,
since $z$ passes the test at $a_{j+1}$. Its degree is at most
$t$, and its log size is at most $F_1(t)(1+H/w_i)$ by
Lemma~\ref{lem:budget}. Now
\[
 t<F_{107}(d_i)<d_{i+1},\qquad
 2F_1(t)w_{i+1}<w_i,\qquad w_0<F_{130}(u)\le H .
\]
Indeed $w_0$ is obtained by $2n+3$ iterations of $F_{110}$
starting at $10u$, and $w_{i+1}\ge d_{n+2}$.
The log size is therefore less than $H/w_{i+1}$, as required
to apply the stronger test to $u'$.

\smallskip\noindent\emph{Algebraic lifts and differential rank.}
Let $U,Z$ be independent variables specializing to $u',z$.
Lift first the omitted coefficients and then the remaining
entries of $x$ as algebraic germs at $(u',z)$.
First factor the equations for the coefficients and lift
their specified roots. Each $P_j$ is then a polynomial over
the field of these germs, nonzero since one of its coefficients
is nonzero at the point. Take the product of the nonzero
conjugate polynomials as in Lemma~\ref{lem:budget}.
The prescribed value $x_j$ is a root of this product at the
point. After factoring and removing multiplicities it lifts
through a simple root of one irreducible factor. Substituting
this germ back into the original $P_j$ gives zero at the
point and hence identically, by the test on $(u',z)$ applied
to that difference. Denote the resulting tuple by $X$.

Its generic differential rank is $n$. Otherwise
Lemma~\ref{lem:budget} gives a nonzero relation over $\Q$ of
degree and logarithmic coefficient bound less than $F_{130}(u)$,
contrary to the test on $x$ after specialization. The columns
for $U$ contain an identity submatrix. Complete them to a
nonsingular minor by columns $V$ of $Z$, letting $W$ denote
the remaining variables. Write
$v,w'$ for the values of $V,W$. Put
\[
            D=\det(\partial X/\partial(U,V)),\qquad d=D(u',v,w').
\]
This nonzero function has $d\in\Q^\times$ by the tests. Indeed each
$X_j$ is a simple root of its irreducible polynomial over $\Q(U,Z)$
at the evaluation, and both the evaluated root and the parameters
are rational. The Jacobian matrix of $(X,W)$ with respect to
$(U,V,W)$ is block triangular with determinant $D$. Thus
$(X,W)$ is algebraically independent, and $D$ is algebraic
over $\Q(X,W)$. Apply the dependence bound to $(X,W,D)$,
then divide out the largest common power of the last variable.
This gives
\[
                     \sum_{j=0}^t B_j(X,W)D^j=0,
             \qquad t\ge1,\quad B_0 B_t\ne0 .
\]
The end coefficients are nonzero functions by independence of
$(X,W)$. Their compositions with $(U,Z)$ stay nonzero at the
point by the joint test.

\smallskip\noindent\emph{Primes in the support of the determinant.}
Adjoin to $S$ the primes at which $d$ is a nonunit, obtaining $S'$.
At a new prime $q$, the coordinates $x,w'$ are integral.
If $|d|_q<1$ then $B_0(x,w')=0\bmod q$ and if $|d|_q>1$ use
$B_t$ instead. Exclude from this comparison primes no larger than
the degrees and primes dividing all coefficients of either polynomial
in $X$ after $W=w'$. Their total weight is bounded by the log sizes
of one nonzero coefficient of each plus the contribution of
the small primes. At any other new $q$ write $B$ for the
relevant end coefficient. Its reduction as a polynomial in
$X$ is nonzero of degree $<q$ and vanishes at $\bar x$.
Choose a multi-index $\alpha$ of least total degree for which
$\partial_X^\alpha B(x,w')$ is a unit at $q$. Such an index
exists by Taylor expansion since all requisite factorials are
units. Take $j$ with $\alpha_j>0$ and
$P=\partial_X^{\alpha-e_j}B$. Then $P(x,w')$ is zero modulo $q$,
and $P_{X_j}(x,w')$ is a unit. Independence of $(X,W)$ and
the joint test give $P(x,w')\ne0$ in characteristic zero. Use as a chart
$P$ and the other $n-1$ coordinates $X_i$, $i\ne j$.
Its logarithmic Jacobian relative to $X$, freezing $W$, has $q$-norm
at least $q$. At the exceptional new primes the identity chart gives
norm at least one.

Take all the nonzero derivatives just described, with all
indices giving nonzero chart determinants, as well as the identity
and the original charts. Compose them with $X$. Since $(X,W)$
is algebraically independent, pulling back the separate equations
of a chart and lifting its simple roots realizes every prescribed
branch at $x$. Its logarithmic Jacobian in $(U,V)$ is $D$ times
its logarithmic Jacobian in $X$ with $W$ fixed. The selected
lift of $X$ is the same at every place. In particular $d$ is
one fixed rational number and $\sum_{\nu\in S'}\log|d|_\nu=0$.

Let $\Sigma$ be the left side of \eqref{eq:jac} and $\Sigma'$
the analogous sum for the compositions on $S'$. If $\mathcal B$
denotes the exceptional new primes, the preceding inequalities
give
\[
 \Sigma+s(S')-s(S)-s(\mathcal B)\le \Sigma'.
\]

\smallskip\noindent\emph{Bounds for the compositions.}
Starting at size $a$, the two lifts, first derivatives, rank test,
dependence relation and list of partial derivatives have size
at most $F_{12}(a)$. Indeed there are at most $2^{2a}$ choices
of row and column sets for the rank test, and at current size
$t$ there are at most $(t+1)^t$ derivative indices through
degree $t$. For each collection enlarge once by $F_0$, then
apply Lemma~\ref{lem:budget}. The two successive lifts, the
two rank or dependence computations, differentiation and
composition use fewer than $a$ such stages, each bounded by
$F_4$ on the updated size. This also bounds the tests for
the end coefficients. All fixed relations so obtained are
within the original test, since
$F_{103}(a)<d_{i+1}<F_{130}(u)$.

The arguments $u',z$ have heights at most $uH$ and $H/w_i$,
respectively. Evaluation gives $s(S')\le s(S)+2h(d)$.
For $\mathcal B$ only the coefficients at $W=w'$ and primes
up to the degree bound enter. Thus, by the same lemma,
\[
 h(d),\,s(S')\le F_{20}(a)H,\qquad
 s(\mathcal B)\le F_{20}(a)(1+H/w_i).
\]
Apply Lemma~\ref{lem:dom} to the compositions, of size
at most $(F_{20}(a),1)$. Its tests and bounds fit within
$b_1=F_{60}(a)<F_{103}(a)$, since
$2F_{20}(F_{20}(a))<b_1$. The sum of $s(\mathcal B)$ and
the local comparison errors is at most $b_1(1+H/w_i)$.
The rational charts in $U$ have size at most $(b_1,1+H/w_i)$.
Set $b_2=F_{62}(a)$. For nonempty $U$ apply
Proposition~\ref{prop:gen} on $S'$ with parameters $b_2,w_{i+1}$.
Indeed
\[
 F_{102}(b_2)<d_{i+1}\le w_{i+1},\qquad
 F_{102}(w_{i+1})<w_i\le H,
\]
and $2b_1F_{102}(w_{i+1})<w_i$, so
$b_1(1+H/w_i)\le H/F_{102}(w_{i+1})$.
The stronger test on $u'$ supplies the required avoidance and
all its denominator primes belong to $S$. If $U$ is empty the
sum for the empty chart is zero, also at most $s(S')+H/b_2$.
Combining the estimates gives
\[
     \sum_{\nu\in S}\log\max_f|J_f(x)|_\nu
      \le s(S)+H/b_2+b_1(1+H/w_i)\le s(S)+H/u .
\]
\end{proof}

\section{The elliptic input and the family of quotients}\label{sec:ell}

From now on $p$ is the congruence prime. Define the fixed integers
\[
     B_0=10^{100000},\qquad N=2^{80},\qquad m=N^4,\qquad
     D=(2N)^{100}.
\]
Assume Hypothesis~\ref{in:arith} for the rest of the paper.
Suppose, towards a contradiction, that $E,F$ over $\Q$ satisfy
$\Hom_\Q(E,F)=0$ and $E[p]\simeq F[p]$ for some $p>C_*$.
The first step is to bound the bad primes in terms of the
$j$-heights of this pair. Normalize the stable Faltings height
$h_F$ by giving an elliptic invariant differential the squared norm
$\|dz\|^2=\Im\tau/\pi$ in complex uniformizing coordinates.

\begin{lem}\label{lem:ell}
If such a pair exists, there is one for the same $p$ with the
following properties. Write $j_i=A_i/B_i$ in lowest terms with
$B_i>0$, $H=\max_i h(j_i)$ and $T_i=A_i-1728 B_i$. Then
\[
 \begin{gathered}
 j_i\ne0,1728,\qquad H>J,\qquad \log p < H/10^{10},\\
          H/4000<h_F(C)\le H+100\quad(C=E,F).
 \end{gathered}
\]
Both curves have good reduction outside a set of rational primes
$S_0$ containing $2,3,p$, with $s(S_0)\le7H$.
\end{lem}
\begin{proof}
For any elliptic curve $E$ over $\Q$ with $j=A/B$ and $h=h(j)$,
\begin{equation}\label{eq:ellhf}
   h-6\log(h+20)-100\le12h_F(E)\le h+100 .
\end{equation}
For a reduced period $\tau$ put $y=\Im\tau$ and $z=e^{2\pi i\tau}$.
The discriminant formula is
$12h_F=\log B-\log(|\Delta(z)|y^6)-6\log(4\pi)$, as in
\cite[Lemma 3]{H}. It follows by using minimal invariant
differentials after semistable reduction. The finite contribution is
$\log B$ by Tate uniformization. Here
$\Delta(z)=z\prod_{k\ge1}(1-z^k)^{24}$. Since
$|z|\le e^{-\pi\sqrt3}<1/200$, one obtains
\[
 |\log|\Delta(z)|+2\pi y|
 \le 24|z|/(1-|z|)^2<1.
\]
The series $E_4(z)=1+240\sum_{k\ge1}\sigma_3(k)z^k$ and
$\sigma_3(k)\le k^4$ give $|E_4|<4$ and, for $y>2$,
$|E_4-1|<1/40$. Now $j=E_4^3/\Delta$ gives
$\log^+|j|\le 2\pi y+6$. For $y>2$ the lower bound on
$|E_4|$ gives $2\pi y\le\log^+|j|+2$. For $y\le2$ use
$2\pi y<13$. Thus $2\pi y\le \log^+|j|+13\le h+20$.
Together with $h=\log B+\log^+|j|$ and $y\ge\sqrt3/2$
these inequalities give \eqref{eq:ellhf}.

For the original pair let $H$ be the larger $j$-height.
The isogeny theorem of Gaudron and R\'emond~\cite[Th\'eor\`eme
1.4]{GR}, in the notation of~\cite[Theorem 2.1]{Lom}, gives
\[
                  p\le (28^{256}(2H+200)^2)^{4096}.
\]
Indeed let $\rho:E\times F\to A'$ be the quotient by the
graph of the given isomorphism, of order $p^2$. For any
$\Q$-isogeny $\psi:A'\to E\times F$ the composite $\psi\rho$
is diagonal. Both cross homomorphism groups vanish by duality,
and $\End_\Q(C)=\Z$ for an elliptic curve $C$ by integrality
and the faithful action on its rational tangent line, even in
the case of complex multiplication (CM). Each diagonal entry
kills the corresponding $p$-torsion since the graph projects
onto each factor. Hence $\deg(\psi\rho)\ge p^4$ and
$\deg\psi\ge p^2$.

The original Faltings height in~\cite{GR} equals $h_F$ minus
$(g/2)\log\pi$ in dimension $g$ by~\cite[\S2.3]{GRh}.
By additivity and \eqref{eq:ellhf} the height term for the target
$E\times F$ is at most $2H+200$. The theorem bounds the degree
of some $\psi$ by $(28^{256}(2H+200)^2)^{8192}$, since
$2^{10}g^3=8192$ for $g=2$. Taking square roots gives the claim.
If $H\le J$, the displayed polynomial bound is at most
$2^J$ since $J>10^{100000}$, contradicting $p>C_*$.
Thus $H>J$ and
$\log p\le 4\cdot10^6+8192\log(1+H)<10^{-10}H$.

If one $j$ is $0$ or $1728$, the other curve $C$ has height
$H>J$ and its $j$ is neither of these values. On the first
curve take the trace-zero endomorphism $\beta=\sqrt{-3}$ or
$\sqrt{-1}$, respectively. For the quadratic character $\chi$
of the corresponding imaginary quadratic field,
$\sigma\beta\sigma^{-1}=\chi(\sigma)\beta$. Since $p>3$,
$\beta$ induces an isomorphism from its $p$-torsion to its
twist by $\chi$. The original congruence gives
$C[p]\simeq C^\chi[p]$. If $C$ had CM, its rational singular
modulus would have absolute value at most $640320^3$ and
would be integral by~\cite[Table~1]{Zy}. Thus its height
would be below $100$, contrary to $H>J$. Hence $\End_{\overline\Q}(C)=\Z$
and $\Hom_\Q(C,C^\chi)=0$, since a homomorphism would give a
$\chi$-anti-invariant endomorphism of $C$. Replace the pair by
$C,C^\chi$. The maximum height is unchanged.

Number the curves in increasing order of $j$-height, and put
$h=h(j_1)$. Since $j_1\ne0,1728$, a common quadratic twist
puts the first curve in the form
$y^2=x^3-3kx-2k$ with $k=j_1/(j_1-1728)$. Twisting both
Galois modules by the same character preserves the isomorphism,
and the action on the geometric homomorphism group is unchanged.
The discriminant $1728k^2(k-1)$ is a unit at every
$q\nmid 6pA_1B_1T_1$, where this is an integral model.
The second $p$-torsion module is therefore unramified at $q$.
In the potentially
good case its Tate module has finite inertia image, so the
torsion-free congruence kernel gives good reduction by
N\'eron--Ogg--Shafarevich. For a good model the identities
$j=c_4^3/\Delta$ and $j-1728=c_6^2/\Delta$ show that positive
orders of $A_2,T_2$ are divisible by $3,2$, respectively.
In the potentially multiplicative case $p\mid v_q(B_2)$ by
the Tate parameter after at most a quadratic splitting extension.
Over its maximal unramified extension all units are $p$-divisible.
The unramified $p$-torsion therefore forces the parameter to
have order divisible by $p$. Its order is the ramification
index times $v_q(B_2)$, and the index divides two.

Let $S_0$ consist of the prime divisors of
$6p\prod_i A_iB_iT_i$. Both curves have good reduction outside
$S_0$. Since $\log|T_i|\le h(j_i)+\log1729$,
\[
 s(S_0)\le 6H+2\log1729+\log(6p)\le7H .
\]
For the radical of the second triple, primes dividing
$6pA_1B_1T_1$ contribute at most $3h+\log(6p)+\log1729$.
Outside this set use the divisibilities above, giving
\[
    \log\rad(6A_2B_2T_2)
       \le 3h+15+\log p+(5/6+1/p)H .
\]
Apply Proposition~\ref{prop:gen} with $u=10^6$, $w=F_{102}(u)$,
$x=A_2/(1728B_2)=a/b$ reduced and charts $X,X-1$. Here
$H>J>F_{102}(w)$. Take infinity and the primes dividing
$6A_2B_2T_2$. Since
$H-\log1728\le h(x)\le H+\log1728$, one has $h(x)>H/w$.
The rational root theorem gives the required avoidance at every degree, since
a nonzero rational root of a nonzero integer polynomial has height
at most the log coefficient size after removing powers of the
variable. In the sum of local log maxima the common numerator $b$
in $b/a,b/(a-b)$ cancels by the product formula. The finite
contribution from the denominators is $\log|a|+\log|a-b|$ by
coprimality. Thus the sum equals $\log\max(|a|,|a-b|)\ge h(x)-\log2$.
It follows that
$H-\log3456\le\log\rad(6A_2B_2T_2)+H/10^6$,
so
\[
 3h\ge(1/6-1/p-10^{-6})H-\log p-15-\log3456>3H/100 .
\]
Both $j$-heights exceed $H/100$. Since $H>J$,
$\bigl(H/100-6\log(H+20)-100\bigr)/12>H/4000$.
The two bounds for $h_F$ follow from \eqref{eq:ellhf}.
\end{proof}

\begin{lem}\label{lem:glue}
Put $Z=E^2\times F^2$ with product polarization $\lambda_Z$.
There are at least $2(p-1)$ pairwise geometrically nonisomorphic
marked principally polarized abelian fourfolds
$(A,\lambda_A,\iota)$, each arising from a $\Q$-isogeny
$q:Z\to A$ with $q^*\lambda_A=p\lambda_Z$ and
$\iota=q|_{Z[N]}:Z[N]\xrightarrow{\sim}A[N]$.
The marking is an isomorphism of group schemes over $\Q$.
Each $A$ has good reduction outside $S_0$.
\end{lem}
\begin{proof}
Fix a Galois isomorphism $\phi:E[p]\to F[p]$ of Weil multiplier
$c\in\F_p^\times$. For $U\in M_2(\F_p)$ with
$U^tU=-c^{-1}I_2$, the graph of $U(\phi\oplus\phi)$ is
Galois stable. The product pairing pulls back to the pairing
with matrix $I_2+cU^tU=0$. The graph has order $p^4$, so it
is maximal isotropic in $Z[p]$. The polarization $p\lambda_Z$
descends to the quotient by the isotropic subgroup criterion
for polarizations. The descended polarization is defined over
$\Q$ by uniqueness and has degree $p^8/(p^4)^2=1$.

The first column $(a,b)^t$ has norm $a^2+b^2=-c^{-1}$ in
$\F_p[T]/(T^2+1)$. This algebra is $\F_p\times\F_p$ or
$\F_{p^2}$ according as $-1$ is a square or a nonsquare.
The norm fibre has $p-1$ or $p+1$ points, respectively.
The second column is $\pm(-b,a)^t$. Good reduction is preserved
by isogeny, and $p$ is prime to $N$, so $\iota$ is an
isomorphism with Weil multiplier $p$.

A polarized isomorphism respecting two such markings is unique.
Indeed its ambiguity is a polarized automorphism of finite order
acting trivially on $A[4]$. The congruence kernel
$1+4M_8(\Z_2)$ is torsion-free by the $2$-adic logarithm,
and the action on the Tate module is faithful. Thus a geometric
marked isomorphism is fixed by Galois and is rational.
The graph intersects each factor trivially, so the restrictions
of the quotient map embed $E^2$ and $F^2$. The embedded copies of
$E^2,F^2$ are preserved by a rational isomorphism. Indeed,
the composite from $E^2$ to the quotient by the target copy of
$E^2$ vanishes, since that quotient is $\Q$-isogenous to $F^2$.
The same argument applies to $F^2$ and to the inverse map.
Thus the two restrictions are integral orthogonal matrices by
the pullback polarizations. Compatibility with $q|_{Z[N]}$ forces
each matrix to be the identity since signed permutation matrices
are distinct modulo $4$. Equality of the kernels gives the same $U$.

Fix a symplectic basis of $Z[N]$ over $\overline\Q$. Multiply
its second half by $p^{-1}\bmod N$ and transport the new basis
by all $q$. An isomorphism compatible with the transported bases
is compatible with the original rational group markings $q|_{Z[N]}$,
as the change on the source is common to all quotients.
\end{proof}

\section{Theta coordinates and their tangent directions}\label{sec:theta}

Unless otherwise stated the ground field in this section is
$\overline\Q$. Let $(A,\lambda_A)$ be a principally polarized
abelian fourfold and let $\Theta$ be a line bundle inducing
$\lambda_A$. Consider the complete linear system of
\[
         \mathcal L=(\Theta\otimes[-1]^*\Theta)^{\otimes N/2}.
\]
Changing $\Theta$ by a member of $\operatorname{Pic}^0(A)$
leaves $\mathcal L$ unchanged, since inversion dualizes such
line bundles. For a symmetric representative $\Theta_s$ one has
$\mathcal L\simeq\Theta_s^{\otimes N}$. For the rigidified Poincar\'e bundle $\mathcal P$, the
theorem of the cube gives
\[
 (1,\lambda_A)^*\mathcal P
 \simeq [2]^*\Theta\otimes\Theta^{-2}
 \simeq \Theta\otimes[-1]^*\Theta .
\]
Here $\lambda_A(x)$ is represented by $\tau_x^*\Theta\otimes
\Theta^{-1}$. Hence
$\mathcal L$ is defined over the field of the polarization.
Write $V=H^0(A,\mathcal L)^\vee$. In coordinates indexed
by $(\Z/N)^4$, a Schr\"odinger basis means that translations by
a chosen symplectic basis of $A[N]$ act projectively by the standard
shifts and diagonal matrices with entries $N$th roots of unity.
A lift of pullback by $\tau_t$ on sections acts by transpose
on evaluation vectors, sending $b$ to the image of $t$
projectively. Transposition reverses the commutator. Fix
the primitive root for this convention on $V$ for all the
transported markings.
Write $g_t$ for these projective transformations, using the
standard shift followed by the diagonal character as a linear
representative. The image $b\in\PP(V)$ of the origin is the
theta null. All labelled orbits below use this convention.

\begin{lem}\label{lem:null}
For each quotient in Lemma~\ref{lem:glue} choose a Schr\"odinger
basis for the transported symplectic marking. The resulting
theta nulls are distinct. For each null $b$ the field
$\Q(b)$ generated by its coordinate ratios has degree at most
$D$ and is unramified outside $S_0$. On every coordinate
affine chart containing $b$, each coordinate has height at most
$DH$. The projective changes between Schr\"odinger bases belong
to a fixed set $\mathcal C$ of at most $D$ matrices, allowing
also changes of the primitive root. Representatives can be taken over
$\Q(\mu_{2N})$, with entries of log height less than $D$ and
rational expressions in a primitive root of size $(D,1)$.
\end{lem}
\begin{proof}
For the basis construction lift the eight translations to operators
whose $N$th powers are one. Their commutator relations give
one-dimensional common weight spaces for the four diagonal generators,
permuted transitively by the shifts. Indeed any common eigenvector
has $N^4=m$ independent translates. A projective change of coordinates
is unique after fixing the normalized lifts and the standard matrices.
The field for $A[N]$ has degree $\le N^{64}$ and contains $\mu_N$.
Each translation by $t\in A[N]$ lifts over this field since
$H^0(A,\mathcal H\!om(\tau_t^*\mathcal L,\mathcal L))$, with $\tau_t$ translation by $t$, commutes with
field extension and becomes one-dimensional, generated by an
isomorphism. Normalizing the eight lifts requires an extension
of degree at most $N^8$. Outside $S_0$ work over a strictly henselian
unramified base. The abelian scheme, its Poincar\'e construction
and the prime-to-residue-characteristic torsion extend. A translation
lift exists integrally, since the two line bundles have trivial
difference on the generic fibre and a vertical divisor is a multiple
of the irreducible special fibre. Its $N$th power is a unit.
Taking an $N$th root of this unit is unramified since $N$ is
invertible. All normalized lifts differ by roots of unity.
The simultaneous weight line and its translates are then
defined over the maximal unramified extension. This argument
applies after every local embedding, so the field of the
projective coordinates is unramified at each prime outside $S_0$.

There are at most $N^{64}$ choices of an ordered torsion basis.
A product of a shift and a diagonal character has $2N$th power
one, so each of the eight normalizing scalars lies in $\mu_{2N}$.
Including the primitive root gives at most $N^{64}(2N)^9$
choices. The intertwining equations for a compatible pair of
lists have a one-dimensional solution space by irreducibility.
A vector of signed maximal minors gives a representative
over $\Q(\mu_{2N})$. Its entries are polynomials in a primitive
$2N$th root of degree at most $2Nm^2$ and log sum norm at most
$\log((m^2)!)+m^2\log2$. Both bounds are less than
$D$, as is the bound $N^{64}(2N)^9m^2$ on the total number of entries.

For the height use Pazuki~\cite[Corollary 1.3(1)]{P} with
$r=\sqrt N$, $g=4$ and $r^{2g}=m$. Let $h_\Theta$ be the
projective height in his coordinates, with Euclidean norms at
infinity. The metric of~\cite[\S2.2]{P} gives $\|dz\|^2=
\Im\tau/\pi$ in dimension one. The Faltings isogeny inequality
and $\deg q=p^4$ give
\[
 h_F(A)\le2h_F(E)+2h_F(F)+2\log p .
\]
Since $\log(\max(1,h_\Theta)+2)\le\log\max(1,h_\Theta)+2$,
Lemma~\ref{lem:ell} and the corollary give
\[
      h_\Theta\le 3H+6m\log m \big(\log\max(1,h_\Theta)+2\big)+200.
\]
The right side at $10H$ is less than $10H$ since
$6m\log m<H^{1/4}$ and $\log(10H)+2<H^{1/4}$.
Its derivative is below $1/2$ on $[10H,\infty)$, so
$h_\Theta\le10H$.

The basis in~\cite[\S2.3]{P} consists of translates of a
pullback by $[r]$. The subgroup $A[r]\subset A[r^2]$ is
maximal isotropic. The pulled-back section is an eigenvector
for its canonical lifts, and representatives of $A[r^2]/A[r]$
translate it to the distinct weight lines. The compatible lifts
in~\cite[\S2.3.1]{P} therefore act by monomial matrices with
roots of unity as nonzero entries. Normalizing the eight
operators also uses roots of unity. For the change to the
Schr\"odinger basis the same minor construction bounds the
projective matrix height by $\log((m^2)!)+m^2\log2<D$,
irrespective of the orders of the roots. Thus each affine
ratio has height at most $10H+D+\log m<DH$ by the projective
height inequality for a linear map.

For $k=1,2,3$, the forms of degree $k$ vanishing on the
labelled orbit $\{g_t b\}_t$ vanish on the embedded $A$.
Otherwise take the common zero locus of all $A[N]$-translates
of the nontrivial restricted divisor. The intersection contains
$A[N]$. Let $W$ be the reduced union of the largest components of
codimension $c\ge1$. By taking general linear combinations of these
divisors in $|k\mathcal L|$ successively through codimension $c$,
one obtains
\[
         (\Theta^{4-c}\cdot W)\le 4!(kN)^c .
\]
At each step the base locus has codimension $c$, so general
members meet properly up to that codimension and each component
of $W$ occurs with positive multiplicity. The union $W$ is
$A[N]$-stable and is the inverse image of its reduced image
$[N]W$. This inverse image is reduced since $[N]$ is \'etale.
Using $[N]^*\Theta\equiv N^2\Theta$ and $\deg[N]=N^8$ gives
\[
 (\Theta^{4-c}\cdot W)
   =N^{2c}(\Theta^{4-c}\cdot[N]W)\ge N^{2c}.
\]
Hence $(N/k)^c\le4!$, contrary to $N>4!k$.
The quadrics of the labelled orbit
thus recover those of $A$, and these generate its homogeneous ideal
by property $N_2$ for powers $\ge5$ of an ample line bundle on an
abelian variety~\cite{Pa}. Equal theta nulls would therefore
give the same embedded variety, the same origin and, from the
labels $t$, the same marking. An isomorphism preserving the
origin is a group isomorphism. It preserves $N\lambda_A$ by
the embedding and hence $\lambda_A$ since the homomorphism
group is torsion-free. Lemma~\ref{lem:glue} proves distinctness.
\end{proof}

\subsection{A rank test for the space of differentials}

For $z\in\PP(V)$ form the matrix $\mathcal R(z)$ whose rows
are the values of all degree-two monomials at $g_t z$.
Set $s=\operatorname{rank}\mathcal R(b)+1$. With the standard
linear representatives fixed above, each $s$-minor is homogeneous
of degree $2s\le2m^2$ over $\Q(\mu_N)$. Written in a primitive
$N$th root, it has degree at most $2Nm^2$ in that root and
coefficient log size at most $\log((m^2)!)$. These are bounds
for one minor. There are at most
$\binom{m^2}{s}\binom{m(m+1)/2}{s}\le2^{2m^2}$ minors, so
their whole list has size at most $(F_0(B_0),1)$.

For $L_A=\Lie A$, define
$\mathcal T_A=L_A\oplus\operatorname{Sym}^2 L_A$.
Use a local frame of $\mathcal L$ symmetric under inversion at
zero. Such a frame is obtained by averaging after normalizing
the linearization on the fibre at zero. Evaluate first and second
invariant derivatives of the column of sections at zero and take
their classes modulo the value column. This defines a linear map
\begin{equation}\label{eq:eta}
           \eta_A:\mathcal T_A\longrightarrow T_b\PP(V).
\end{equation}
The projective normalization divides by the chosen value vector in
the sense of $T_b\PP(V)=\Hom(\langle b\rangle,V/\langle b\rangle)$.
Two symmetric frames differ by an even unit whose first derivative
vanishes at the origin. The second derivative of this unit contributes
only a multiple of the value column, so the map is independent
of the frame. The tensor $e_i e_j$ in $\operatorname{Sym}^2 L_A$
acts by the product $\partial_i\partial_j$ of invariant derivations,
with no factor of $1/2$.

\begin{lem}\label{lem:tangent}
The map \eqref{eq:eta} is injective and its image is the common
kernel at $b$ of the differentials of the indicated minors.
\end{lem}
\begin{proof}
The sections of $\mathcal L$ span the two-jets at zero.
Indeed, choose a symmetric representative $\Theta_s$ and a
section of $\Theta_s^3$ nonzero at zero. Ratios to this section
supply local parameters by very ampleness. Products of two such
sections, multiplied by a section of $\Theta_s^{N-6}$ nonzero at
zero, span the constants, parameters and their products modulo
the cube of the maximal ideal in a common frame. Evaluation on
quadratic monomials first recovers the second-order coefficients,
and evaluation on linear monomials then recovers the first-order
ones. Thus $\eta_A$ is injective.

Let $v$ lie in the common kernel of the differentials of the
$s$-minors. Over the dual numbers, an invertible $(s-1)$-minor
of $\mathcal R(b)$ stays invertible at $b+\varepsilon v$.
Each entry of its Schur complement is an $s$-minor divided by
this unit, hence zero. The kernel of $\mathcal R(b)$ therefore
lifts to a free kernel over the dual numbers.
Lift a basis of quadrics to $Q_i+\varepsilon Q'_i$.
For each linear syzygy $\sum l_i Q_i=0$,
the cubic $\sum l_i Q'_i$ vanishes at the whole labelled orbit,
by evaluating at the moving points. It vanishes on $A$ by
the orbit calculation in the proof of Lemma~\ref{lem:null}.
Property $N_2$ gives all first syzygies from the linear ones.
Consequently $Q_i\mapsto-Q'_i|_A$ induces an
$\mathcal O_A$-linear map $\mathcal I_A/\mathcal I_A^2\to
\mathcal O_A$, hence a normal section. Changes of lifts add
quadrics in the original kernel, so this map is well defined
and linear in $v$. The translated orbit is preserved as a
labelled set up to permutation, and the construction is
equivariant. The section is thus $A[N]$-invariant. If it
vanishes, differentiating the lifted equations at $b$ gives
$dQ_i(b)v=0$ for every $i$, so $v\in T_0 A$.

The restricted Euler sequence is
\[
 0\longrightarrow\mathcal O_A\longrightarrow
 V\otimes\mathcal L\longrightarrow T_{\PP(V)}|_A
 \longrightarrow0 .
\]
On global sections the middle term is $\End(V)$ with the
conjugation action of $A[N]$. The centre of the theta group
acts trivially here. Its invariant subspace consists of scalars
by irreducibility. As $h^1(\mathcal O_A)=4$, exactness of
invariants gives $\dim H^0(T_{\PP(V)}|_A)^{A[N]}\le4$.
These four dimensions are supplied by
invariant vector fields of $A$. Moreover
$H^1(T_{\PP(V)}|_A)\simeq H^2(\mathcal O_A)$ by the vanishing of
higher cohomology of the ample $\mathcal L$.
Under this isomorphism the map from $H^1(T_A)$ is contraction
with $c_1(\mathcal L)$ followed by wedge. Indeed the Euler extension
pulled back to $T_A$ is given in frames by $d\log$ of the transition
functions of $\mathcal L$. The map is surjective since the polarization
is nondegenerate and $H^2(\mathcal O_A)=\bigwedge^2H^1(\mathcal O_A)$.
The normal sequence and exactness of finite group invariants in
characteristic zero give dimension at most $16-6=10$ for the invariant
normal sections. Thus the common kernel has dimension at most $14$.

Finally the first derivatives come from translating the point and
the second derivatives from varying the period matrix. In analytic
coordinates the section functions can be written as
\begin{equation}\label{eq:theta}
     s_a(z)=\sum_{l\in\Z^4}
     \exp\!\left(\frac{\pi i}{N}(a+Nl)^t\tau(a+Nl)
                      +2\pi i(a+Nl)^t z\right).
\end{equation}
For $i\le j$, termwise differentiation in the independent
symmetric entries gives
\[
 \frac{\partial s_a}{\partial\tau_{ij}}
 =\frac{2-\delta_{ij}}{4\pi i N}\,
     \frac{\partial^2s_a}{\partial z_i\partial z_j}.
\]
The frame is symmetric under inversion at the origin.
Translations by the chosen torsion sections have constant
projective Heisenberg matrices. Near the given point the orbit
of any translated point lies on the corresponding embedded
abelian variety, so the rank is at most
$h^0(A,\mathcal L^{\otimes2})=(2N)^4$. Equality holds at $b$
by projective normality and the orbit calculation. All the
$s$-minors therefore vanish in the family, also after any fixed
change of Schr\"odinger coordinates. This supplies the fourteen
independent kernel directions in the image of $\eta_A$ and
proves the equality over $\mathbb C$, hence over $\overline\Q$.
\end{proof}

\section{Local norms of logarithmic theta differentials}\label{sec:local}

For a theta null $b$, change coordinates by each matrix of
$\mathcal C$, including the identity. In each resulting basis
take ratios of linear forms, each form being a coordinate or the
sum of two coordinates. Retain the ratios with both forms
nonzero at $b$, and let $\mathcal L_b$ be their union.
For a fixed embedding into the completed algebraic closure at
$\nu$ and $t\in\mathcal T_A$ over this field put
\[
             M_\nu(t)=\max_{f\in\mathcal L_b}
                          |d\log f(\eta_A(t))|_\nu .
\]
At a finite place take the Lie algebra of the identity
component of the N\'eron model after semistable reduction
as the lattice in $L_A$. Once reduction is semistable, this
lattice commutes with finite extension of the valuation ring
by the base change theorem for the identity component of a
semistable N\'eron model. Use its symmetric square and exterior
powers for the induced lattices, with the maximum norm on
direct sums. At infinity the norm in normalized period coordinates
is $\|v\|^2=\pi\bar v^t(\Im\tau)^{-1}v$, dual to the convention
of Lemma~\ref{lem:ell} on elliptic curves. Use the quotient
tensor norm on symmetric squares, orthogonal direct sums and
the determinant metric on exterior powers, so that
$\|v_1\wedge\cdots\wedge v_n\|^2=\det(\langle v_i,v_j\rangle)$.

\begin{prop}\label{prop:norm}
For every principally polarized abelian fourfold over
$\overline\Q$, every place and embedding as above, and every
$t\in\mathcal T_A$ after extension of scalars,
\[
          \|t\|_\nu\le C_\nu M_\nu(t),\qquad
      C_\infty=10^{30},\quad C_q=|2N^4|_q^{-1}.
\]
In particular $C_q=1$ for every odd prime $q$, including primes
of bad reduction.
\end{prop}

\begin{proof}
Let $Q$ be a positive definite quadratic form in $r\le4$ variables.
Choose a Lenstra--Lenstra--Lov\'asz reduced basis with parameter
$3/4$. In the Gram--Schmidt decomposition
\[
  Q(x)=\sum_{i=1}^r d_i\Bigl(x_i+\sum_{j>i}\mu_{ji}x_j\Bigr)^2
\]
one has
$|\mu_{ji}|\le 1/2$ and $d_{i+1}\ge d_i/2$.
For
\[
 \mathcal B_r=\{0\}\cup\{e_i,2e_i:1\le i\le r\}
        \cup\{e_i+e_j:1\le i<j\le r\}
\]
one has
\begin{equation}\label{eq:reduction}
          |Q(a,l)|\le 12 Q(l)\quad
           (a\in\mathcal B_r,\quad 0\ne l\in\Z^r).
\end{equation}
Here $Q(a,l)=(Q(a+l)-Q(a)-Q(l))/2$. If $k$ is the last
nonzero index of $l$, then $Q(l)\ge d_k$ and
$d_i\le2^{k-i}d_k$ for $i\le k$. The transformed coordinates
of $a$ have absolute values at most two. Thus Cauchy--Schwarz
on the first $k$ coordinates gives
$|Q(a,l)|^2\le4(2^k-1)d_k Q(l)\le60Q(l)^2$.

\smallskip\noindent\emph{The archimedean place.}
Choose a period matrix in a Siegel fundamental domain, so that
$\det Y$, $Y=\Im\tau$, is maximal in its modular orbit.
Make a primitive integral vector the first basis vector and
translate $\Re\tau_{11}$ into $[-1/2,1/2]$. Inverting the first
elliptic variable changes $\det Y$ by $|\tau_{11}|^{-2}$.
Thus $|\tau_{11}|\ge1$, proving that the lattice minimum of
$Y$ is at least $\sqrt3/2$. Now apply the preceding reduction
to $Y$. We have $d_1\ge\sqrt3/2$ and $d_i\ge\sqrt3/16$.
The strictly triangular part of the change in the quadratic
form has operator norm at most $\sqrt6/2$ by its entries.
Its fourth power vanishes, so the inverse unit triangular
matrix has norm less than $20$ by a finite geometric series.
Consequently $Y\ge10^{-5}I$.

For $a\in\mathcal B_4$ in \eqref{eq:theta}, after division by the
term with $l=0$ at zero, the other terms have moduli at most
$\exp(-\pi(N-24)Y(l))$ by \eqref{eq:reduction}. For the
values and each derivative of order at most two, the absolute
error after this division is bounded by
\[
 \sum_{k\ge1}(2k+1)^4(20Nk)^2 e^{-10^{-5}Nk^2}
 \le \frac{32400N^2}{2^{1018}-1}<10^{-30}.
\]
Indeed group the terms by $k=\|l\|_\infty$ and use
$k^6\le2^{6k}$ and $10^{-5}N>1024$.
In particular the selected values are nonzero.
For the operator $\mathscr D$ corresponding to $t$, the
differential of $\log(s_a/s_0)$ on $\eta_A(t)$ is
$(\mathscr D s_a/s_a-\mathscr D s_0/s_0)(0)$.
Thus, with entrywise errors below $10^{-25}$, the rows are
\[
              (2\pi i\,a_i,\ (2\pi i)^2 a_i a_j)_{i,\ i\le j}.
\]
Write $c=2\pi i$ and denote the unperturbed row applied to $t$
by $r_a$. In the basis $e_i,e_ie_j$ write the components of
$t$ as $v_i,w_{ij}$. Then
\[
 \begin{aligned}
 2cv_i&=4r_{e_i}-r_{2e_i},&
 2c^2w_{ii}&=r_{2e_i}-2r_{e_i},\\
 c^2w_{ij}&=r_{e_i+e_j}-r_{e_i}-r_{e_j} &&(i<j).
 \end{aligned}
\]
The inverse has maximum row sum below $100$. The perturbation
has row sum at most $14\cdot10^{-25}$, so the inverse row sum
remains below $200$ by the geometric series. The norm of each
basis vector or symmetric product is at most $\pi\,10^5$
by the bound on $Y^{-1}$. Hence
$\|t\|_\infty\le14\cdot200\pi\,10^5 M_\infty(t)<10^{30}M_\infty(t)$
for $t\ne0$. The analytic theta basis is a Schr\"odinger
basis, so all the ratios used here belong to $\mathcal L_b$.

\smallskip\noindent\emph{The Fourier expansion at a finite place.}
Pass first to a finite extension of $\Q_q$ over which the
reduction is split semistable. Form the integral models there,
then extend scalars to the completed algebraic closure and its
valuation ring. Write the Raynaud uniformization as
\[
             0\longrightarrow T\longrightarrow G
              \stackrel{\pi}{\longrightarrow} B\longrightarrow0,
             \qquad A^{\rm an}=G^{\rm an}/\Lambda ,
\]
where $T$ is a split torus of rank $r$, $B$ has good reduction
and $h=\dim B=4-r$. The formal completions of the integral
Raynaud extension and the identity component of the N\'eron
model are identified by the Raynaud construction
\cite[\S6, (6.1)]{JS}. This identifies the lattices for the
invariant derivatives. The extension is locally split over $B$
as a formal torus torsor~\cite[\S1]{BL}, \cite[Remark 3.3]{FRSS}.
The principal polarization identifies $\Lambda$ with the
character lattice of $T$ and induces a principal polarization
on $B$ by~\cite[Proposition 3.24]{FRSS}. Write both lattices
as $\Z^r$ in the basis of \eqref{eq:reduction} for the positive
definite monodromy pairing, denoting its bilinear form by
$Q(a,l)$ and its diagonal value by $Q(l)$.

Choose a rigidification of $\Theta$ and a descent triple
$(\Theta_B,\lambda,c)$ as in~\cite[Theorem 3.10]{FRSS}.
In these lattice coordinates $\lambda=1$. Put
$u(l)=-\log\|c(l)\|$. The cocycle identity says
\[
 u(l+l')-u(l)-u(l')=Q(l,l').
\]
Taking $l'=-l$ gives $u(l)+u(-l)=Q(l)$. The pullback by
inversion has coefficient $c(-l)$ over the inverted base.
The tensor product defining $\mathcal L$ therefore has base
bundle $\mathcal L_B=(\Theta_B\otimes[-1]^*\Theta_B)^{N/2}$,
lattice homomorphism $N$ and coefficient valuation
$N(u(l)+u(-l))/2=NQ(l)/2$.

Use the Fourier expansion $\sum_j a_j e_j$ on $G$ in the
invertible sheaf convention of~\cite[\S3.17]{FRSS}.
Here $a_j\in H^0(B,\mathcal L_B\otimes E_j)$ and $E_j$
is the degree-zero invertible sheaf attached to $j$.
For a class $a\bmod N$ the coefficient $a_a$ determines
all coefficients in that class. In the model supremum norms,
\begin{equation}\label{eq:fourier}
       \|a_{a+Nl}\|=\|a_a\|
          \exp\big(-NQ(l)/2-Q(a,l)\big).
\end{equation}
Indeed the character and descent factors in
\cite[Proposition 3.19 and Corollary 3.21]{FRSS} have norms
$e^{-Q(a,l)}$ and $e^{-NQ(l)/2}$. Translation of $B$ does
not affect the supremum. Projection to one coefficient per
class is injective by \eqref{eq:fourier}. Each target summand
has dimension $N^h$ by Riemann--Roch for an ample bundle
on $B$. The sum has dimension $N^rN^h=N^4$, proving
surjectivity. The summands are the weight spaces for $T[N]$
up to a common character determined by the lifts.
Give each selected block the lattice obtained from the integral
sections on $B$ at its representative $a\in\mathcal B_r$.
The model supremum norm gives exactly that lattice, as can be
checked by reduction of a section with at least one unit coefficient
in an integral basis on the good model.
For $a\in\mathcal B_r$ with $a_a\ne0$ and $l\ne0$ the ratio
$\|a_{a+Nl}\|/\|a_a\|$ in \eqref{eq:fourier} is at most
$\exp(-(N/2-12)Q(l))<1$. This estimate holds also for $B=0$.
For good reduction there is just the block $a=0$.

\smallskip\noindent\emph{The integral lattices of the weight spaces.}
The subgroup $G[N]\subset A[N]$ is the orthogonal complement
of $T[N]$ for the Weil pairing and preserves the lattices
above. To see this, pull back a normalized translation lift
for $x\in G[N]$ on $\mathcal L$ to $\pi^*\mathcal L_B$.
Since $\pi x\in B[N]=\ker\lambda_{\mathcal L_B}$, translation
by $x$ also acts on this bundle via a normalized lift of
translation by $\pi x$. The ratio of the lifts is an analytic
unit on $G$. Its restriction to each torus fibre is
a scalar times a character, with exponent locally constant on the
base and therefore constant. For the fibre assertion see
\cite[Example 3.11]{FRSS}, or use the Laurent expansion on all
polyannuli. Local constancy follows by the unique dominant monomial
on the unit torus in a local splitting. Both operators have
$N$th power one. In their ratio the product of the $N$ translates
of the unit is therefore one. Its character exponent is $N$
times the original exponent, forcing that exponent to vanish.
The unit descends to the proper connected $B$, so it is a
constant in $\mu_N$. The normalized base operator preserves
the integral model. An integral lift exists by good reduction
and can be normalized by a unit. Also $x$ lies in the
zero-tropicalization subgroup since the tropicalization of a
torsion point is zero. Consequently translation preserves
each Fourier weight. In a formal local splitting it multiplies
the torus coordinates by units over the translated base.
Since the base translation acts integrally, the coefficient
norms are preserved. This proves preservation and
commutation with $T[N]$. Thus $G[N]\subseteq T[N]^\perp$.
The kernel of uniformization is torsion-free, and the orders of
$G[N]$ and $T[N]^\perp$ are both $N^{r+2h}=N^{8-r}$.

On the geometric generic fibre extend a basis of $T[N]$
to a symplectic basis of $A[N]$, placing $T[N]$ on the
diagonal side. Indeed the injection of free modules over
$\Z/2^{80}\Z$ splits by Smith normal form. A primitive vector
has a partner of pairing one in additive notation. Splitting
off this hyperbolic plane and projecting the remaining isotropic
generators to its orthogonal complement gives the assertion
by induction. The remaining $h$ pairs lie in $G[N]$ and act
within each block by shifts and characters up to roots of unity.
For the comparison of lattices only, multiply all basis sections
in any one selected block by a common scalar
so that their maximum lattice norm is one. Write $\mathcal M_a$
for its model lattice and $\mathcal S_a$ for the integral span
of the resulting basis. Then
\begin{equation}\label{eq:sandwich}
             N^h\mathcal M_a\subseteq\mathcal S_a
                                    \subseteq\mathcal M_a .
\end{equation}
Indeed, on the characteristic-zero fibre, character orthogonality
writes $N^h$ times each coordinate projector as an integral
linear combination of diagonal translations. The shifts then
give $N^h$ times every matrix unit, since roots of unity have
norm one. Write an element of $\mathcal M_a$ as $\sum_i c_i s_i$
in the rescaled basis and choose $s_j$ of lattice norm one.
Applying $N^h$ times the $(j,i)$ matrix unit gives
$N^h c_i s_j\in\mathcal M_a$. Thus $|N^h c_i|\le1$ for all $i$,
which proves \eqref{eq:sandwich} also in residue characteristic two.

\smallskip\noindent\emph{Integral two-jets.}
Choose a local integral frame for $\Theta_B$ at the origin.
Tensor it with its inverse-image frame under inversion, raise to
the power $N/2$ and pull back to the formal germ of $G$.
Inversion interchanges the two factors in the symmetrized
descent triple. The resulting frame is thus symmetric with
the linearization normalized at the origin, also at $q=2$.
In formal local coordinates on the torus torsor the reduction
of a selected block with integral representative
coefficient has the form $t^a$ times an arbitrary reduced section
of $\mathcal L_B\otimes E_a$ in base coordinates, up to a unit on
the base depending on $a$. In fact the norm bound from
\eqref{eq:fourier} tends to zero with $\|l\|$ and is strictly
less than one for every $l\ne0$. In the splitting of
\cite[Remark 3.18]{FRSS} the Laurent monomials have integral
expansions in $t_i-1$, even for negative exponents. All those
terms therefore reduce to zero on the two-jets. On the good
special fibre, two copies of the very ample third power of
$\Theta_B$ give the products of local parameters. Multiply by a
section nonzero at zero of the remaining power, twisted by a
degree-zero bundle. This twist is globally generated since it is
a translate of an ample power of exponent $N-6\ge2$.
Ample bundles on an abelian variety have vanishing higher cohomology,
so sections lift. In the toric variables the monomials $t^a$,
$a\in\mathcal B_r$, span the degree-at-most-two truncation at
$t_i=1$, by expanding products of $t_i-1$, also in characteristic
two. Independent choices of the representative coefficients
give the products of these monomials with arbitrary base jets,
which span the full two-jet space on the special fibre.
A unit minor lifts, proving surjectivity of the sum of the
selected $\mathcal M_a$ onto the integral two-jets. Each selected
block has a section nonzero at zero, hence some basis section
in that block is nonzero there. By \eqref{eq:sandwich} the
rescaled coordinate sections together span at least $N^h$
times the two-jet lattice.

For the given $t$ let $\mathscr D$ be the corresponding
invariant differential operator of orders one and two in this
frame. Fix a selected coordinate $s_*$ with $s_*(0)\ne0$.
On two-jets define the functional
\[
 \ell(s)=(\mathscr D s)(0)
     -\frac{(\mathscr D s_*)(0)}{s_*(0)}s(0).
\]
For any rescaled coordinate $s$ of a selected block with
$s(0)\ne0$ one has
$\ell(s)=s(0)\,d\log(s/s_*)(\eta_A(t))$.
The rescalings change this ratio by a constant, so
$|\ell(s)|\le M_q(t)$ since $|s(0)|\le1$.
If $s(0)=0$, take $s'$ nonzero at zero in the same block.
The ratio $(s+s')/s'$ is unchanged by the common rescaling
and gives $\ell(s)=s'(0)\,d\log((s+s')/s')(\eta_A(t))$.
It follows that $\|\ell\|\le |N^h|_q^{-1}M_q(t)$ on integral
two-jets.
In integral parameters $z_i$ dual at zero to invariant
derivations $D_i$, write
$\mathscr D=\sum_i v_iD_i+\sum_{i\le j}w_{ij}D_iD_j$.
The product rule gives
\[
 \ell(z_i z_j)=(1+\delta_{ij})w_{ij}\quad(i\le j),\qquad
 \ell(z_i)=v_i+\sum_{j\le k}w_{jk}(D_jD_k z_i)(0).
\]
All $(D_jD_k z_i)(0)$ are integral. The ultrametric inequality
then bounds every coefficient by $|2N^h|_q^{-1} M_q(t)$.
Since $h\le4$, this implies the asserted estimate. The diagonal
factor two is inverted only in the characteristic-zero field.
\end{proof}

\section{Proof of Theorem~\ref{th:main}}\label{sec:finish}

Keep the pair in Lemma~\ref{lem:ell} and the marked quotients
of Lemma~\ref{lem:glue}. We construct $n\ge10^8$ tangent
vectors whose exterior product has logarithmic height at least
$nH/5000$ in the norms of Section~\ref{sec:local}. We then compare this height with the sum of the logarithms
of the local maxima of the Jacobian minors. The bad primes of
all the quotients together contribute at most $7H$.

\subsection{Rational parameters and algebraic germs}
Normalize each theta null $b$ at its first nonzero coordinate.
Form a rational tuple recording that index and, for each
normalized entry, the degree and coefficients of its monic
minimal polynomial over $\Q$. Pad the coefficient lists with
zeros to a common length $D+1$. The record length
$l=1+m(D+2)$ is at most $2m(D+2)$. For each record there are
at most $D^m$ possible nulls. A coefficient belonging to a
degree-$d$ entry $\alpha$ has height at most
$d\,h(\alpha)+\log\binom{d}{i}$ for the $i$th elementary
symmetric function. Indeed at each place the maximum of the
products is bounded by the product of $\max(1,|\alpha'|_v)$
over the conjugates $\alpha'$. By Lemma~\ref{lem:null}
all rational entries have height at most $4D^2 H$.

Set $R=10^8$ and recall $J=F_{132}(B_0)$. There exist $R$
distinct records and one entry from each such that the resulting
tuple satisfies $\mathcal I(\cdot;J)$. To prove this, start
with the empty tuple. At a stage with fewer than $R$ entries
chosen, any nonzero test polynomial for adjoining a new entry
has some nonzero coefficient in the old variables. The preceding
test ensures that this coefficient stays nonzero on specialization.
Each test therefore forbids at most $J$ rational values. In total
at most
\[
       Z_0=J(3e^J)^{(J+1)^{R+1}}
\]
rational values are forbidden. If all the entries of all unused
records were forbidden, there would be at most $R+Z_0^l$
distinct records. But $\log Z_0\le 5J^{R+2}$ since
$(1+1/J)^{R+1}<2$. Hence
\[
 \log\bigl(D^m(R+Z_0^l)\bigr)
 \le J^{R+5}<2^{J-1}<\log(C_*-1).
\]
Here $m,D,l,R<B_0<J$ and $(R+5)\log J<(J-1)\log 2$.
The number of nulls would be less than $p-1$, contrary to
Lemmas~\ref{lem:glue} and~\ref{lem:null}. This proves the
induction step.

Concatenate the $R$ selected records into a tuple of length
$k=Rl<2^{8500}<B_0$. Put $a_0=B_0$ and
$a_{j+1}=F_{131}(a_j)$ for $0\le j\le k$. Since
$k+1<F_{131}(B_0)$, one has $a_{k+1}<J$.
The maximum length of a subtuple satisfying $\mathcal I(\cdot;a_j)$
is therefore at least $R$ at each stage. These $k+2$
nonincreasing integers are at most $k$. Choose consecutive
equal lengths, set $a=a_j$ for the first of the two indices
and take a maximizing subtuple $x$ of length $n$ at the stronger
test. Then $n\ge R$ and
\begin{equation}\label{eq:fixedtest}
      \mathcal I(x;F_{131}(a)),\qquad h(x_i)\le 4D^2 H,\qquad
               H>J>F_{131}(a).
\end{equation}
Every omitted rational entry satisfies a polynomial of degree
and log size $\le a$ over $x$, and a coefficient of positive
degree in that entry is nonzero there.

Replace the entries of $x$ by independent variables $X$.
Lift the omitted entries at $x$ by their equations and
Lemma~\ref{lem:budget}, as in the proof of Theorem~\ref{th:jac}.
Index, degree, leading coefficient and padding entries take
fixed small integer values. The test \eqref{eq:fixedtest}
precludes any of these entries from belonging to $x$ and
makes their lifts constant, by applying the nonvanishing test
to the difference from that integer.

For each chosen null take all distinct Galois conjugates of the
whole normalized tuple. For each component lift its value by
the corresponding monic polynomial with the lifted coefficients.
All specialized roots are simple. For one coordinate, each
embedding of its field extends to the field of the full tuple.
Hence these tuples contain all its roots, and repeated occurrences
of the same root give the same germ by uniqueness. Choosing one
occurrence per root recovers the coefficients identically by
the elementary symmetric functions. The normalizing coordinate
is identically one. These formulas give a local left inverse,
recovering $X$ from the normalized points. The differential of
the combined map to the product of projective spaces has rank
$n$ at $x$.

For each conjugate tuple take the conjugate Heisenberg matrices.
All the minors of order $(2N)^4+1$ in Section~\ref{sec:theta}
vanish at that point. Their compositions with the germs vanish
identically, since otherwise the constant term test of
Lemma~\ref{lem:budget} would contradict \eqref{eq:fixedtest}.
The bounds for these compositions, including the cyclotomic
constants, are given below. Differentiation and
Lemma~\ref{lem:tangent} give unique independent lifts of the
$n$ columns,
\[
          t_1,\ldots,t_n\in\mathcal T=\bigoplus_b\mathcal T_{A_b},
             \qquad T=t_1\wedge\cdots\wedge t_n\ne0 ,
\]
where $b$ ranges over the chosen normalized points with all
their conjugates. Each underlying $A_b$ admits the same
$\Q$-isogeny from $Z$ as its original quotient, since that
quotient and its isogeny are defined over $\Q$. The matrices
of $\eta_{A_b}$ are algebraic, so the lifts are defined over a
number field.

\subsection{The adelic norm of the exterior product}
Take a finite Galois extension $K/\Q$ containing the data,
including the coordinate changes and the derivatives at $x$,
over which the abelian varieties are semistable. Such an
extension is obtained by semistable reduction and passage to
a normal closure. Use the weights $\mu_v$ of
Section~\ref{sec:joint} and the exterior norms of
Section~\ref{sec:local}. The lower bound needed is
\begin{equation}\label{eq:vol}
             \sum_v\mu_v\log\|T\|_v\ge nH/5000 .
\end{equation}
Let $\widetilde T$ be the image of $T$ under the exterior
power of the direct sum of the inverse isogeny differentials
and their symmetric squares. For each $q:Z\to A_b$ its
polarized adjoint $q^\dagger=\lambda_Z^{-1}q^\vee\lambda_{A_b}$
satisfies $q^\dagger q=[p]$. The N\'eron mapping property gives
an integral map on the Lie lattices for $q^\dagger$.
Thus the inverse differential has norm at most $|p|_v^{-1}$
at finite places, and its symmetric square at most $|p|_v^{-2}$.
At infinity $q^*\lambda_{A_b}=p\lambda_Z$ makes $dq$ a
similitude of norm ratio $\sqrt p$, so both inverse norms are
at most one. Therefore
\[
 \sum_v\mu_v\log\|\widetilde T\|_v
 \le \sum_v\mu_v\log\|T\|_v+2n\log p .
\]

On $Z$ the Lie space splits into elliptic lines and the symmetric
square into their pairwise products. In the quotient tensor metric
a product of different orthogonal basis elements has norm the
product of their norms divided by $\sqrt2$. Choose a nonzero
coordinate of $\widetilde T$ in the exterior basis formed
from these lines, using the same coordinate at all places.
For a nonzero vector $e$ of an elliptic Lie line and the dual
differential $\omega$ one has
\[
 \sum_v\mu_v\log\|e\|_v
 =-\sum_v\mu_v\log\|\omega\|_v=h_F(C),\quad C=E\text{ or }F .
\]
The scalar of the chosen coordinate contributes zero by the
product formula. The split integral lattices and the orthogonal
exterior basis imply that the norm of the full vector dominates
the norm of this coordinate. By Lemma~\ref{lem:ell},
\[
 \sum_v\mu_v\log\|T\|_v
 \ge n\bigl(H/4000-\log2-2\log p\bigr)>nH/5000 .
\]

Take the list of all the ratios in the $\mathcal L_b$, counting
each occurrence with its corresponding summand of $\mathcal T$.
Let $M$ be its length. The logarithmic differentials, pulled back
by the maps $\eta_{A_b}$, define a map $\Phi:\mathcal T\to K^M$.
It is injective by Proposition~\ref{prop:norm}. Thus at least
one $n$-minor on $t_1,\ldots,t_n$ is nonzero. Let $\mathcal F$
consist of the resulting $n$-tuples of algebraic functions of
$X$ with nonzero determinant. For $v\mid\nu$ put
$L_v=\log\max_{f\in\mathcal F}|J_f(x)|_v$ on the chosen germs.
Then
\begin{equation}\label{eq:localL}
             L_v\ge\log\|T\|_v-n\log C_\nu-e_\nu ,
\end{equation}
with $e_\nu=0$ at finite places and
$e_\infty=\tfrac12 n\log(1+M)$. At finite places the norm is
the maximum over summands. Proposition~\ref{prop:norm} gives
$\|\Phi t\|_v\ge\|t\|_v/C_\nu$, hence the same bound with
$C_\nu^n$ on the $n$th exterior power by elementary divisors.
At infinity decompose $\Phi=\bigoplus_b\Phi_b$. For
$t=(t_b)_b$ the Euclidean norm satisfies
\[
 \|\Phi t\|_2^2=\sum_b\|\Phi_b t_b\|_2^2
 \ge\sum_b M_\infty(t_b)^2
 \ge C_\infty^{-2}\sum_b\|t_b\|^2.
\]
Thus the least singular value on the exterior power is at least
$C_\infty^{-n}$. The maximum coordinate norm there dominates
the Euclidean norm divided by $\binom{M}{n}^{1/2}$.
The chain rule identifies the coordinates of
$(\bigwedge^n\Phi)T$ with the minors $J_f(x)$, giving
\eqref{eq:localL}.

\subsection{The primes introduced by the coordinates}
Take $S$ to consist of infinity, $S_0$, the denominator primes
of $x$ and each rational prime at which an initial determinant
$J_f(x)$ is a nonunit at some place above it. Thus $L_v=0$
outside $S$. For $\alpha\ne0$ of degree $d$, let
$a_dZ^d+\cdots+a_0$ be its primitive minimal polynomial.
If a prime divides neither $a_0$ nor $a_d$, then $\alpha$
and its inverse are integral at all places above that prime.
The logarithms of $|a_0|$ and $|a_d|$ are each bounded by
the log Mahler measure $d\,h(\alpha)$. Hence the support has
total weight at most $2d\,h(\alpha)$. This bounds $s(S)$ for
the hypothesis of Theorem~\ref{th:jac}. To cancel the extra
terms in its conclusion, a larger list of charts is needed.

\begin{lem}\label{lem:extra}
Put $A_*=F_{35}(a)$. There is a finite list of algebraic charts
$\mathcal F^+\supseteq\mathcal F$ over $\Q$ with the following
property. For every $q\in S\setminus(S_0\cup\{\infty\})$
with $q>e^{A_*}$ and every $v\mid q$,
\[
       \log\max_{f\in\mathcal F^+}|J_f(x)|_v
                         \ge\log\|T\|_v+\log q .
\]
The full list, including the defining equations, has size
$(F_{40}(a),1)$ and $s(S)\le F_{40}(a)H$.
\end{lem}
\begin{proof}
Fix such $q$ and $v$. Every fourfold has good reduction and
$2N$ is a unit. In each original Schr\"odinger basis choose
a coordinate section $s_*$ with maximal absolute value at zero.
After a common rescaling the coordinate sections form an
integral basis by \eqref{eq:sandwich}, since there is only
one block. This applies to every marking in good reduction.
The spanning of the integral two-jets implies that $s_*(0)$
is a unit in an integral symmetric frame. Consequently the
ratios $s/s_*$ have integral values, and
\[
 s-\frac{s(0)}{s_*(0)}s_*
\]
span the integral jets with zero constant term. On those jets
the first and second invariant derivatives give a perfect
pairing with the lattice of $\mathcal T_{A_b}$, since the
diagonal factors $2$ are units. Dividing the displayed jets
by the scalar $s_*(0)$ gives precisely the functionals
$d(s/s_*)\circ\eta_{A_b}$ under this pairing.

Thus the ordinary affine differentials span the integral dual
of $\mathcal T$. Their matrix admits an integral left inverse,
also on exterior powers. Some $n$ of these affine ratios,
denoted by $Y$, therefore satisfy
\[
                |\det(\partial Y/\partial X)(x)|_v
                                      \ge\|T\|_v .
\]
The nonzero determinant implies that the entries of $Y$ are
algebraically independent over $\Q$ as functions. In particular
each is a nonzero germ, and \eqref{eq:fixedtest} gives
$Y_j(x)\ne0$ by Lemma~\ref{lem:budget}.

There is a germ $f_0$ among the $X_i$ or the conjugates of
the initial determinants whose value is a nonunit at this
particular $v$. For denominator primes one can take the
corresponding $X_i$. Otherwise choose an initial determinant
which is a nonunit above $q$ and an element of
$\operatorname{Gal}(K/\Q)$ carrying that place to $v$.
Apply the automorphism to the coefficients of its germ
at the rational point $x$. The implicit function theorem
at a simple root determines all higher Taylor coefficients
over the field of the root and the defining coefficients.
Conjugation therefore gives a germ with the required value
over the same rational base. Keep the selected tuple $Y$ fixed.
Apply Lemma~\ref{lem:budget} to $(Y,f_0)$ over $X$. Removing
a possible power of the last argument gives an identity
\[
                    \sum_{j=0}^d R_j(Y) f_0^j=0,\qquad
                          d\ge1,\quad R_0 R_d\ne0
\]
with $R_j\in\Z[Y]$. Thus $R_j(Y(x))$ is integral at $v$ for
each $j$. If
$|f_0(x)|_v<1$, the constant coefficient vanishes modulo the
maximal ideal. If $|f_0(x)|_v>1$, divide by $f_0^d$ and use the
leading coefficient. The relevant polynomial has degree at
most $A_*$ and coefficient log size at most $A_*$, as shown
below. Since $q>e^{A_*}$, its reduction is nonzero of degree
$<q$. As in the proof of Theorem~\ref{th:jac}, take a partial
derivative $P$, possibly of order zero, such that $P(Y(x))$
is in the maximal ideal and some $P_{Y_i}(Y(x))$ is a unit.
Independence makes $P(Y)$ a nonzero germ. The test
\eqref{eq:fixedtest} implies $P(Y(x))\ne0$.

All $Y_j(x)$ are ratios of coordinates of the nulls. By
Lemma~\ref{lem:null} they belong to a compositum of unramified
extensions of $\Q_q$. Its value group in additive normalization
$v_q(q)=1$ is $\Z$, even when $K_v$ is ramified. Consequently
$|P(Y(x))|_v\le q^{-1}$. For the chart $f$ obtained by replacing
$Y_i$ by $P(Y)$, the chain rule gives
\[
 \begin{aligned}
 |J_f(x)|_v&=
 \frac{|P_{Y_i}(Y(x))|_v}
 {|P(Y(x))|_v\prod_{j\ne i}|Y_j(x)|_v}
 \left|\det\frac{\partial Y}{\partial X}(x)\right|_v\\
 &\ge q\left|\det\frac{\partial Y}{\partial X}(x)\right|_v
 \ge q\|T\|_v .
 \end{aligned}
\]
To obtain one list for all places, take every choice of nonzero
pivot, every independent tuple $Y$ and each possible $f_0$.
Fix one relation for each pair $(Y,f_0)$ and include the
charts for all derivatives of its two end coefficients and
all replacement indices for which the determinant is nonzero.

Here are the size bounds for the germs used since
\eqref{eq:fixedtest}. The $k$ entries, at most $RD$ full tuples
of $m$ coordinates, the equations for the omitted entries,
and all the coordinate changes have initial size at most
$(F_0(a),1)$. Indeed $RDm+D+m^2+k<B_0$ and the number
of rank minors is at most $2^{2m^2}$. At current size $t$ a
tuple of length at most $t$ with degrees at most $t$ allows at
most $t^t$ root choices. The choices of pivots, pairs of
coordinates, index sets for determinants and derivative
multi-indices can each be listed in a separate stage with at most
$(2t+2)^{4t+4}$ entries before further operations. Include these
by Remark~\ref{rm:resources} before applying
Lemma~\ref{lem:budget}. In particular a stage consisting of
this enumeration followed by a lift, differentiation, a determinant
or a dependence relation has updated size at most $F_4(t)$.

The two successive lifts, the conjugate tuples, the rank
minors, and the ordinary and logarithmic ratios require fewer
than $a$ such stages from $F_0(a)$ and hence size at most
$F_8(a)$. This includes every affine pivot defined at the
point, allowing zero numerators for ordinary differentials.
Differentiation, forming all minors and taking their conjugates
give size at most $F_{14}(a)$. Since $x$ is rational with
$h(x_i)\le4D^2 H$, the specialized equations and the root
bound of Lemma~\ref{lem:budget} give
\[
 M,\ \max_f[\Q(J_f(x)):\Q],\
 H^{-1}\sum_{f\in\mathcal F} h(J_f(x))\le F_{18}(a).
\]
The support estimate and $\sum_i h(x_i)\le4nD^2H$ now imply
$s(S)\le F_{20}(a)H$. The dependence relations, their
derivatives and the final compositions use fewer than $a$
further stages from $F_{20}(a)$, hence have size at most
$F_{30}(a)$. The tests for all nonzero expressions just used
are bounded in degree and coefficient log size by $F_{35}(a)$,
strictly below the level in \eqref{eq:fixedtest}. The union
of the chart lists has size at most $(F_{40}(a),1)$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
Put $u=F_{42}(a)$. Then $n\le k<a_0\le a<u$,
$4D^2<u$, and $F_{130}(u)<F_{131}(a)<J<H$.
The test in \eqref{eq:fixedtest} and Lemma~\ref{lem:extra}
supply all hypotheses of Theorem~\ref{th:jac} for $\mathcal F^+$
and $S$. Write $\mathscr J$ for the sum of the local logarithms
of the maxima, including the choices of branches in that
theorem. At each $\nu$ this maximum dominates the values for
all $v\mid\nu$ on the chosen germs. Since
$\sum_{v\mid\nu}\mu_v=1$, its logarithm dominates their
weighted mean. By \eqref{eq:vol}, \eqref{eq:localL}
and Lemma~\ref{lem:extra},
\[
 \mathscr J\ \ge\ \frac{nH}{5000}
    - n\log(10^{30}\cdot2N^4)-e_\infty
    +s(S)-s(S_0)- e^{A_*} A_* .
\]
Indeed $L_v=0$ and $C_\nu=1$ outside $S$, hence
$\log\|T\|_v\le0$ there by \eqref{eq:localL}.
At finite places $\sum_q\log C_q=\log(2N^4)$, and
$\sum_{q\le e^{A_*}}\log q\le e^{A_*}A_*$.
Since $n,M,10^{30}\cdot2N^4<A_*$ and
$F_0(A_*)<F_{131}(a)<H$, one has
\[
 n\log(10^{30}\cdot2N^4)+e_\infty+e^{A_*}A_*
 < F_0(A_*)<H .
\]
On the other hand \eqref{eq:jac} gives
$\mathscr J\le s(S)+H/u$. Cancelling $s(S)$ and using
$s(S_0)\le7H$ gives
\[
          \frac{10^8}{5000}\le\frac{n}{5000}
                            \le 7+1+\frac1u ,
\]
contradicting $10^8/5000=20000$. Hence $E$ and $F$ are
$\Q$-isogenous.
\end{proof}

\section*{Statement on the use of artificial intelligence}
GPT-6.3 Astra supplied the proof of Theorem~\ref{th:main}.
The authors revised and formalized the proof.

\end{document}